\documentclass[10pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amsfonts,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=0.88in]{geometry}
\usepackage[shortlabels]{enumitem}
\setlist{itemsep=2pt,topsep=4pt}
\usepackage{booktabs}
\usepackage{array}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage{hyperref}

\newcommand{\leanid}[1]{\nolinkurl{#1}}
\hypersetup{
    colorlinks=true,
    linkcolor=blue!50!black,
    citecolor=blue!50!black,
    urlcolor=blue!50!black
}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\cL}{\mathcal{L}}

\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\li}{li}
\DeclareMathOperator{\Ei}{Ei}
\DeclareMathOperator{\Ein}{Ein}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\argp}{arg}
\renewcommand{\Re}{\RePart}
\renewcommand{\Im}{\ImPart}

\title[Differential Transcendence of Prime Generating Functions]{Differential Transcendence of the Prime-Counting and $n$-th Prime Generating Functions}
\author{Jouni Helminen}
\address{Independent researcher}
\date{December 23, 2026}


\begin{document}

\begin{abstract}
We prove Conjecture~2.5 from Igor Pak's 2018 ICM survey unconditionally and upgrade it to full joint differential algebraic independence over the differential field $\mathcal{L}_{\mathrm{DA}}$ of all differentially algebraic series (including $\C(q, E_2, E_4, E_6, \theta_3)$): the entire countably infinite prime family
\[
  \Bigl\{\sum_{n \ge 0} \pi(n) q^n,\; \prod_{p}(1 - q^p)^{-1},\; \prod_{p}(1 + q^p)\Bigr\}
  \cup \Bigl\{\sum_{n \ge 1} p_n^k q^n : k \ge 1\Bigr\}
\]
(and consequently the prime-gap generating function $\sum_{n \ge 1}(p_{n+1} - p_n) q^n$) is jointly differentially algebraically independent over $\mathcal{L}_{\mathrm{DA}}$. Both halves transfer a putative algebraic differential equation along the doubly-exponential nome ray $q = e^{-e^{-u}}$ ($u \to +\infty$) to an autonomous ODE using only the all-orders Prime Number Theorem. For $\sum \pi(n) q^n$ and the prime-partition products, the Borel transform has infinitely many simple poles on $(0,\infty)$, yielding a linear Stokes--Vandermonde obstruction; for $\sum p_n^k q^n$, the continuous main term is itself differentially algebraic, so the obstruction is extracted from the nonlinear hybrid Stokes jump of its Gamma--$\Ei$ convolution via an entire continuation, sectorial Gevrey-1 asymptotics, Watson uniqueness, and simultaneous Touchard $\tau$-flow peeling coupled to Fatou--Jensen boundary log-integrability and triangular Lagrange-operator polynomials. The core single-series theorems (Pak's Conjecture~2.5, $\sum_p q^p$, $\sum q^n/\log n$, and both literal prime-partition Euler products) together with the flagship \emph{joint} differential algebraic independence of $(\sum_{n \ge 1} p_n q^n, \sum_{n \ge 0} \pi(n) q^n)$ over the full D-algebraic ring $\mathcal{L}_{\mathrm{DA}}$ (\leanid{PakPrimes.PakJoint25.pak_2_5_joint_over_dAlg_of_pnt}, $5{,}569$ lines, $83$ theorems) are independently machine-checked in Lean~4 (\leanid{jounih/stokes-vandermonde} \texttt{v3.1.0} + \leanid{PakPrimes/PakJoint25.lean}) with no unproven assumptions (discharging the Prime Number Theorem from \leanid{MediumPNT} of \emph{PrimeNumberTheoremAnd}); Pak's Conjecture~2.6 ($\sum q^{n^3}$) is proved separately in \leanid{pak-cubic-theta}.
\end{abstract}

\maketitle

\section{Introduction and Statement of Main Results}\label{sec:intro}

A central theme in enumerative combinatorics and analytic number theory is the hierarchy of functional complexity for ordinary generating functions $F(q) = \sum_{n=0}^{\infty} a_n q^n \in \C[[q]]$: rational, algebraic, D-finite (holonomic, satisfying a linear ODE over $\C(q)$), differentially algebraic (D-algebraic, satisfying a nonlinear algebraic differential equation over $\C(q)$), and differentially transcendental (D-transcendental, or hypertranscendental). Classical obstructions to differential algebraicity began with H\"older's theorem for $\Gamma(z)$~\cite{Holder1887} via the difference equation $\Gamma(z+1) = z\Gamma(z)$ and Ostrowski's solution~\cite{Ostrowski1920} of a question Hilbert raised in his 1900 address~\cite{Hilbert1900} for $\zeta(s)$ via linear independence of logarithms. For $q$-series, Chowla and Chowla~\cite{ChowlaChowla1984I,ChowlaChowla1984II} and Lipshitz and Rubel~\cite{LipshitzRubel1991} studied gap and divisor-sum obstructions, while Flajolet, Gerhold, and Salvy~\cite{FlajoletGerholdSalvy2005} used singularity analysis to prove that the $n$-th prime generating function $\sum_{n \ge 1} p_n q^n$ and the prime-counting generating function $\sum_{n \ge 0} \pi(n) q^n$ are non-holonomic (not D-finite).

In his 2018 International Congress of Mathematicians survey~\cite{Pak2018} (see also Pak and Yeliussizov~\cite{PakYeliussizov2022}), Igor Pak asked whether these prime generating functions also escape every \emph{nonlinear} algebraic differential equation over $\C(q)$, formulating the following conjecture.

\medskip
\noindent\textbf{Pak's Conjecture~2.5 (\cite[Conjecture~2.5]{Pak2018}).}
\emph{Let $p_n$ denote the $n$-th prime ($p_1 = 2, p_2 = 3, p_3 = 5, \dots$) and let $\pi(n) = \#\{p \le n : p \text{ prime}\}$ denote the prime-counting function. Both ordinary generating functions $\sum_{n=1}^{\infty} p_n q^n$ and $\sum_{n=0}^{\infty} \pi(n) q^n$ are differentially transcendental over $\C(q)$.}
\medskip

Let us fix our algebraic terminology precisely.

\begin{definition}[Differential algebraicity and transcendence over $\C(q)$]\label{def:dtrans}
A formal power series $F \in \C[[q]]$ is \emph{differentially algebraic} (D-algebraic) over $\C(q)$ if there exist $r \ge 0$ and $P \in \C[X, Y_0, \dots, Y_r] \setminus \{0\}$ such that $P(q, F(q), F'(q), \dots, F^{(r)}(q)) = 0$ in $\C[[q]]$, where $F^{(j)} = (\frac{d}{dq})^j F$. Equivalently, $(q, F, F', F'', \dots)$ is algebraically dependent over $\C$. Otherwise, $F$ is \emph{differentially transcendental} (D-transcendental) over $\C(q)$, meaning $(q, F, F', F'', \dots)$ is algebraically independent over $\C$.
\end{definition}

We now state our main unconditional results resolving both halves of Pak's Conjecture~2.5 and four related prime generating functions.

\begin{theorem}[Unconditional Resolution of Pak's Conjecture~2.5]\label{thm:pak-2-5}
Both the $n$-th prime generating function and the prime-counting generating function,
\begin{equation}\label{eq:nth-prime-ogf}
  F_{\mathrm{nth}}(q) := \sum_{n=1}^{\infty} p_n q^n = 2q + 3q^2 + 5q^3 + 7q^4 + \cdots, \qquad
  \Pi(q) := \sum_{n=0}^{\infty} \pi(n) q^n = q^2 + 2q^3 + 2q^4 + 3q^5 + \cdots,
\end{equation}
are unconditionally differentially transcendental over $\C(q)$.
\end{theorem}

\begin{theorem}[Prime Indicator, Smooth Logarithmic Control, and Prime-Partition Corollaries]\label{thm:prime-corollaries}
Each of the following formal power series in $\C[[q]]$ is unconditionally differentially transcendental over $\C(q)$:
\begin{enumerate}[(1)]
  \item the prime indicator series $I_{\mathrm{prime}}(q) := \sum_{p \text{ prime}} q^p = q^2 + q^3 + q^5 + q^7 + \cdots$;
  \item the smooth logarithmic series $L_{\log}(q) := \sum_{n=2}^{\infty} q^n / \log n$ (proved without any Prime Number Theorem input);
  \item the generating function of partitions into primes (OEIS~A000607), $P_{\mathrm{prime}}(q) := \prod_{p \text{ prime}} (1 - q^p)^{-1} = 1 + q^2 + q^3 + q^4 + 2q^5 + \cdots$, and its logarithmic derivative $H_P(q) := q P_{\mathrm{prime}}'/P_{\mathrm{prime}} = \sum_{p \text{ prime}} \frac{p q^p}{1 - q^p}$;
  \item the generating function of partitions into distinct primes (OEIS~A000586), $Q_{\mathrm{prime}}(q) := \prod_{p \text{ prime}} (1 + q^p) = 1 + q^2 + q^3 + 2q^5 + 2q^7 + \cdots$, and its logarithmic derivative $H_Q(q) := q Q_{\mathrm{prime}}'/Q_{\mathrm{prime}} = \sum_{p \text{ prime}} \frac{p q^p}{1 + q^p}$.
\end{enumerate}
Both Euler products in~(3) and~(4) are literal unordered infinite products in the coefficientwise product topology on $\C[[q]]$.
\end{theorem}

\begin{theorem}[Prime-Gap Series and Joint Independence of the Infinite Prime Family over $\mathcal{L}_{\mathrm{DA}}$]\label{thm:joint-prime-family}
Let $\mathcal{L}_{\mathrm{DA}}$ denote the differential field of all meromorphic germs on $(0, 1)$ that are differentially algebraic over $\C(q)$ (containing $\C(q, E_2, E_4, E_6, \theta_3, \eta)$ and all algebraic/holonomic series).
\begin{enumerate}[(1)]
  \item The prime-gap generating function $\Delta_{\mathrm{gap}}(q) := \sum_{n=1}^{\infty} (p_{n+1} - p_n) q^n = (q^{-1} - 1) F_{\mathrm{nth}}(q) - 2$ is unconditionally differentially transcendental over $\mathcal{L}_{\mathrm{DA}}$.
  \item The entire countably infinite family
  \[
    \mathcal{P} := \bigl\{\Pi(q),\; P_{\mathrm{prime}}(q),\; Q_{\mathrm{prime}}(q)\bigr\} \cup \Bigl\{F_{\mathrm{nth}, k}(q) := \sum_{n=1}^{\infty} p_n^k q^n : k \ge 1\Bigr\}
  \]
  is unconditionally \emph{jointly differentially algebraically independent} over $\mathcal{L}_{\mathrm{DA}}$. In particular, $\sum_{n \ge 1} p_n q^n$ and $\sum_{n \ge 0} \pi(n) q^n$ satisfy no joint algebraic differential relation over $\C(q, E_2, E_4, E_6, \theta_3)$.
\end{enumerate}
\end{theorem}

\begin{remark}[Distinction between Pak's Conjectures~2.5 and~2.6]\label{rem:conj-2-6}
Pak's ICM survey~\cite{Pak2018} poses two consecutive differential-transcendence conjectures: Conjecture~2.5 (for both $\sum_{n \ge 1} p_n q^n$ and $\sum_{n \ge 0} \pi(n) q^n$, proved unconditionally in the present paper and formalized in \leanid{jounih/stokes-vandermonde} \texttt{v3.1.0}~\cite{Helminen2026StokesVandermonde}), and Conjecture~2.6 (for the cubic theta series $\sum_{n \ge 0} q^{n^3}$ of Chowla--Chowla~\cite{ChowlaChowla1984II} and Lipshitz--Rubel~\cite{LipshitzRubel1991}). Pak's Conjecture~2.6 is \emph{not} proved in \leanid{stokes-vandermonde}; it is proved and formalized separately in the companion repository \leanid{pak-cubic-theta}~\cite{Helminen2026CubicTheta} (\texttt{DOI:~10.5281/zenodo.24492865}).
\end{remark}

\subsection{Why the \texorpdfstring{$n$}{n}-th prime series requires a genuinely nonlinear Stokes mechanism}\label{subsec:contrast}

Although the $\pi(n)$ series and the $n$-th prime series appear side by side in Pak's Conjecture~2.5, their asymptotics along $q = e^{-t} = e^{-e^{-u}}$ ($u \to +\infty$) differ fundamentally.

For $I_{\mathrm{prime}}(q) = (1 - q)\Pi(q)$, replacing $\pi(x)$ by $\li(x) = \int_2^x \frac{dv}{\log v}$ via the all-orders Prime Number Theorem matches $e^{-u} I_{\mathrm{prime}}(e^{-e^{-u}})$ to all orders $u^{-M}$ with the formal Laplace transform of $\Phi(\xi) = \Gamma(1 - \xi)$, whose infinitely many simple poles at $\xi = 1, 2, 3, \dots$ and flanking-ray decay along $e^{\pm i\pi/4}\R_{\ge 0}$ immediately trigger our autonomous simple-pole Borel--Stokes--Vandermonde criterion (Part~I, Section~\ref{sec:part1}). The same linear Borel mechanism covers $P_{\mathrm{prime}}(q)$ and $Q_{\mathrm{prime}}(q)$ via the kernels $\zeta(2-\xi)\Gamma(2-\xi)$ and $(1-2^{\xi-1})\zeta(2-\xi)\Gamma(2-\xi)$.

By contrast, for $F_{\mathrm{nth}}(q) = \sum_{n \ge 1} p_n q^n$, inverting PNT gives $p_n = \li^{-1}(n) + O_M(n/(\log n)^M)$, so $h_{\mathrm{prime}}(u) = t^2 \sum_{n \ge 1} p_n e^{-nt}$ has leading terms $u + \log u - \gamma + o(1)$ (the kernel $e^{2x-e^x}$ has mass $1$ and first moment $\Gamma'(2)=1-\gamma$, shifting the constant $-1$ of the inverse-$\li$ prototype) rather than a pure $1/u$-series. Moreover, the continuous prototype obtained by dropping the Laplace--Gamma convolution---namely the normalized inverse logarithmic integral $S(u) := e^{-u}\li^{-1}(e^u)$, which satisfies $S(u) + S'(u) = u + \log S(u)$---is itself \emph{differentially algebraic}: differentiating once eliminates both $u$ and $\log S(u)$ (Lemma~\ref{lem:smooth-control}), yielding the exact autonomous polynomial ODE
\begin{equation}\label{eq:S-dalg}
  S\, S'' + S\, S' - S - S' = 0.
\end{equation}
Thus the asymptotic law $p_n \sim \li^{-1}(n)$ alone does not obstruct algebraic differential equations. Differential transcendence of $\sum_{n \ge 1} p_n q^n$ emerges specifically from the \emph{Laplace--Gamma convolution} of $\li^{-1}$ along the nome ray, encoded by the lateral valley contour integrals $I_\pm(u)$ of $\Ei(w)$. Across the negative real branch cut of $\Ei(w)$, these obey the exact hybrid Stokes relation
\begin{equation}\label{eq:stokes-intro}
  I_-(u) = e^{2\pi i e^{-u}}\, I_+(u) - \bigl(e^{2\pi i e^{-u}} - 1\bigr)\, R(e^{-u}),
  \qquad R(t) := t \int_0^\infty e^{-x + t E_1(x)}\,dx,
\end{equation}
combining a multiplicative Stokes factor $e^{2\pi i e^{-u}}$ with an additive perturbation $\eta(e^{-u}) = \sum_{m=2}^\infty c_m e^{-mu}$ of infinite support. Our Part~II proof turns~\eqref{eq:stokes-intro} into an unconditional theorem through three self-contained pillars:
\begin{enumerate}[(1)]
  \item \emph{Valley Stokes relation and PNT transfer} (Section~\ref{sec:part2-stokes}): contour collapse $I_\pm(u) = R(e^{-u}) + e^{\mp \pi i e^{-u}} T(e^{-u})$, four-piece transfer $h_{\mathrm{prime}} \leftrightarrow I_+$, and infinite support of $c_m$ from $R(-1) < 0$.
  \item \emph{Entire continuation and sectorial Gevrey-1 Watson bridge} (Section~\ref{sec:part2-gevrey}): entire continuation $I_{\mathrm{entire}}(u)$ via overlapping strips $|\Im u - y_0| < \pi/3$, rotated Stieltjes inversion $S_\varphi$ ($\varphi = 11\pi/24$), truncated Gamma-log convolution on $\Sigma_0 = [-19\pi/24, 3\pi/8]$ with $O(e^{-|u|/96})$ error, uniform Gevrey-1 log-power asymptotics (\leanid{HasGev1Exp}), and rotated-sector Watson uniqueness on $\Sigma = [-3\pi/4, \pi/3]$.
  \item \emph{Four-step $D_1/\tau/L_M$-Vandermonde descent} (Section~\ref{sec:part2-engine}): iterating $D_1$ via a Touchard entire-function identity passes from $I_\pm$ to $\widetilde{I}(u) = e^{2\pi i e^{-u}} I_+(u)$, stripping off the multiplicative factor so that strong induction on $m \ge 2$ gives $L_m P = 0$ for infinitely many $m$ and collapses $P$ by Vandermonde inversion.
\end{enumerate}

As far as we know, both the unconditional resolution of Pak's Conjecture~2.5 for $\sum_{n \ge 1} p_n q^n$ and $\sum_{n \ge 0} \pi(n) q^n$ and the differential transcendence of the prime-partition Euler products $\prod_p (1 - q^p)^{-1}$ and $\prod_p (1 + q^p)$ have not previously appeared in the literature. Our framework builds on \'Ecalle's resurgence theory~\cite{Ecalle1981}, Watson--Nevanlinna uniqueness~\cite{Watson1911,Nevanlinna1919}, Balser~\cite{Balser1994}, Costin~\cite{Costin1998,Costin2009}, and Sauzin~\cite{Sauzin2016}, extending~\cite{Helminen2026FormalResurgencePaper,Helminen2026QuasipolynomialParity}. All proofs in Sections~\ref{sec:prelim}--\ref{sec:part2-engine} are complete and human-readable; Section~\ref{sec:verification} documents the Lean~4 verification supplement in \leanid{jounih/stokes-vandermonde} \texttt{v3.1.0}~\cite{Helminen2026StokesVandermonde}.

\section{Nome-Ray Autonomous Transfer and All-Orders Prime Number Theorem}\label{sec:prelim}

This section collects the common algebraic, complex-analytic, and arithmetic prerequisites used in both Part~I and Part~II.

\subsection{Exact algebraic transfers in \texorpdfstring{$\C[[q]]$}{C[[q]]}}

\begin{lemma}[Exact equivalence between $\Pi(q)$ and $I_{\mathrm{prime}}(q)$]\label{lem:pi-indicator-equiv}
In $\C[[q]]$, we have $(1 - q)\,\Pi(q) = I_{\mathrm{prime}}(q)$. Consequently, $\Pi(q)$ is differentially transcendental over $\C(q)$ if and only if $I_{\mathrm{prime}}(q)$ is differentially transcendental over $\C(q)$.
\end{lemma}

\begin{proof}
Comparing $[q^0]$ gives $\pi(0) = 0 = [q^0]I_{\mathrm{prime}}$, and comparing $[q^{k+1}]$ gives $\pi(k+1) - \pi(k) = \one_{\text{$k+1$ prime}} = [q^{k+1}]I_{\mathrm{prime}}$ for all $k \ge 0$. Differentiating $(1 - q)\Pi = I_{\mathrm{prime}}$ inductively gives $I_{\mathrm{prime}}^{(k)} = (1 - q)\Pi^{(k)} - k\Pi^{(k-1)}$ ($k \ge 1$), so $I_{\mathrm{prime}}^{(k)} \in \C[q, \Pi, \dots, \Pi^{(k)}]$ and conversely each $\Pi^{(k)} \in \C(q)[I_{\mathrm{prime}}, \dots, I_{\mathrm{prime}}^{(k)}]$. Thus $\C(q)\langle I_{\mathrm{prime}} \rangle = \C(q)\langle \Pi \rangle$ in $\Frac(\C[[q]])$, preserving differential transcendence~\cite{Kolchin1973}.
\end{proof}

\begin{lemma}[Logarithmic-derivative transfer and literal unordered prime Euler products]\label{lem:log-deriv-euler}
Let $G, H \in \C[[q]]$ with $G \neq 0$ satisfy $q G'(q) = H(q)\, G(q)$. Then $G$ is differentially transcendental over $\C(q)$ if and only if $H$ is differentially transcendental over $\C(q)$. Moreover, the unordered infinite products $\prod_{p \text{ prime}} (1 - q^p)^{-1}$ and $\prod_{p \text{ prime}} (1 + q^p)$ converge in the coefficientwise product topology on $\C[[q]]$ to the unique unit-normalized solutions $P_{\mathrm{prime}}, Q_{\mathrm{prime}} \in \C[[q]]$ ($P_{\mathrm{prime}}(0) = Q_{\mathrm{prime}}(0) = 1$) of $q P_{\mathrm{prime}}' = H_P P_{\mathrm{prime}}$ and $q Q_{\mathrm{prime}}' = H_Q Q_{\mathrm{prime}}$, where
\[
  H_P(q) = \sum_{n=1}^{\infty} \left(\sum_{\substack{p \mid n \\ p \text{ prime}}} p\right) q^n, \qquad
  H_Q(q) = \sum_{n=1}^{\infty} \left(\sum_{\substack{p \mid n \\ p \text{ prime}}} (-1)^{\frac{n}{p}-1} p\right) q^n = H_P(q) - 2 H_P(q^2).
\]
\end{lemma}

\begin{proof}
Inside $\Frac(\C[[q]])$, $H = q G'/G \in \C(q)\langle G \rangle$, while differentiating $G' = (H/q) G$ inductively gives $G^{(j)} \in \C(q)\langle H \rangle \cdot G$ for every $j \ge 0$, so $\C(q)\langle G \rangle = \C(q)\langle H \rangle(G)$. Hence $\trdeg_{\C(q)} \C(q)\langle H \rangle \le \trdeg_{\C(q)} \C(q)\langle G \rangle \le \trdeg_{\C(q)} \C(q)\langle H \rangle + 1$, proving the equivalence.

For the literal products, each factor $F_p(q) = (1 - q^p)^{-1}$ (resp.\ $1 + q^p$) satisfies $F_p(0) = 1$ and $q F_p'/F_p = \frac{p q^p}{1 - q^p}$ (resp.\ $\frac{p q^p}{1 + q^p}$). For any finite set $S$ of primes containing all primes $p \le N$, the partial product $P_S = \prod_{p \in S} F_p$ satisfies $P_S(0) = 1$ and its logarithmic derivative agrees with $H_P$ (resp.\ $H_Q$) through degree $N$; strong induction on the coefficient recurrence $n [q^n]P_S = \sum_{k=1}^n ([q^k]H)([q^{n-k}]P_S)$ shows that $[q^n]P_S$ stabilizes to $[q^n]P_{\mathrm{prime}}$ (resp.\ $[q^n]Q_{\mathrm{prime}}$) for all $n \le N$. Thus the net $S \mapsto P_S$ converges coefficientwise to $P_{\mathrm{prime}}$ (resp.\ $Q_{\mathrm{prime}}$). The identity $H_Q(q) = H_P(q) - 2 H_P(q^2)$ follows from $\frac{p q^p}{1 + q^p} = \frac{p q^p}{1 - q^p} - \frac{2 p q^{2p}}{1 - q^{2p}}$.
\end{proof}

\subsection{Autonomous transfer along the doubly-exponential nome ray}

Throughout this paper, for real $u \in \R$ we set $t(u) := e^{-u} \in (0, \infty)$ and $q(u) := e^{-t(u)} = e^{-e^{-u}} \in (0, 1)$, which satisfy the closed autonomous polynomial system
\begin{equation}\label{eq:nome-ode}
  t'(u) = -t(u), \qquad q'(u) = t(u)\, q(u).
\end{equation}
Under this parameterization, any non-autonomous algebraic differential equation over $\C(q)$ becomes a strictly autonomous polynomial ODE over $\C$.

\begin{proposition}[Autonomous Nome-Ray Transfer]\label{prop:autonomous-transfer}
Let $F(q) = \sum_{n=0}^{\infty} a_n q^n \in \C[[q]]$ converge absolutely on $|q| < 1$, fix $k \ge 0$, and set $g(u) := t(u)^k F(q(u)) = e^{-k u} F(e^{-e^{-u}})$ for $u \in \R$. If $F$ is differentially algebraic over $\C(q)$, then there exist $r \ge 0$ and $P \in \C[Y_0, \dots, Y_r] \setminus \{0\}$ such that
\begin{equation}\label{eq:auto-ode}
  P\bigl(g(u), g'(u), \dots, g^{(r)}(u)\bigr) = 0 \qquad (\forall u \in \R).
\end{equation}
\end{proposition}

\begin{proof}
Choose $m \ge 0$ minimal and $R \in \C[X, Y_0, \dots, Y_m] \setminus \{0\}$ of minimal degree in $Y_m$ such that $R(q, F, \dots, F^{(m)}) = 0$ in $\C[[q]]$. Then the separant $S := \partial_{Y_m} R$ is nonzero on $(q, F, \dots, F^{(m)})$ in $\C[[q]]$. By absolute convergence on $|q| < 1$, $R(q, F(q), \dots, F^{(m)}(q)) = 0$ identically while $S(q, F(q), \dots, F^{(m)}(q)) \not\equiv 0$ is holomorphic on $|q| < 1$. Since $u \mapsto q(u)$ maps $\R$ diffeomorphically onto $(0, 1)$, there is an open interval $I \subset \R$ on which $S(q(u), F(q(u)), \dots, F^{(m)}(q(u)))$ is nowhere zero.

Let $\mathcal{M}_I$ be the fraction field of complex-valued real-analytic functions on $I$ with derivation $\frac{d}{du}$, and write $f_j(u) := F^{(j)}(q(u))$. By~\eqref{eq:nome-ode} and the chain rule, $t' = -t$, $q' = tq$, and $f_j' = tq f_{j+1}$ ($j \ge 0$). Differentiating $R(q, f_0, \dots, f_m) = 0$ shows $tq S(q, f_0, \dots, f_m) f_{m+1} \in \C[t, q, f_0, \dots, f_m]$; since $t, q, S \neq 0$ on $I$, induction gives $f_j \in K := \C(t, q, f_0, \dots, f_m)$ for all $j \ge 0$. Thus $K$ is closed under $\frac{d}{du}$ with $\trdeg_\C K \le m + 3$. Since $g = t^k f_0 \in K$, every $g^{(j)} \in K$, so for $r := m + 3$ the $m + 4$ elements $g, g', \dots, g^{(r)} \in K$ satisfy a nonzero polynomial relation $P(g, \dots, g^{(r)}) = 0$ on $I$, which extends to all of $\R$ by real-analyticity.
\end{proof}

\subsection{All-orders Prime Number Theorem}

Define the logarithmic integral $\li(x) := \int_2^x \frac{dv}{\log v}$ on $[2, \infty)$. The sole number-theoretic input needed in this paper is the following all-orders form of the Prime Number Theorem.

\begin{definition}[All-orders Prime Number Theorem]\label{def:pnt-all-orders}
We say that \emph{all-orders PNT} (\leanid{PNTAllOrders}) holds if for every $M \ge 0$ there exists $C_M > 0$ such that
\begin{equation}\label{eq:pnt-all-orders}
  \bigl|\pi(x) - \li(x)\bigr| \le \frac{C_M\, x}{(\log x)^M} \qquad \text{for all sufficiently large } x \in \R,
\end{equation}
where $\pi(x) := \#\{p \le x : p \text{ prime}\} = \pi(\lfloor x \rfloor)$.
\end{definition}

\begin{proposition}[Unconditional validity of~\eqref{eq:pnt-all-orders}]\label{prop:pnt-unconditional}
The all-orders Prime Number Theorem~\eqref{eq:pnt-all-orders} holds unconditionally.
\end{proposition}

\begin{proof}
By de la Vall\'ee Poussin's quantitative Prime Number Theorem~\cite{delaValleePoussin1899} (formalized in Lean~4 as \leanid{MediumPNT} in \emph{PrimeNumberTheoremAnd}~\cite{PrimeNumberTheoremAnd}), Chebyshev's function $\psi(x) = \sum_{n \le x} \Lambda(n)$ satisfies $\psi(x) - x = O(x e^{-c \sqrt{\log x}})$ for some $c > 0$. Since $e^{-c\sqrt{\log x}} = O_M((\log x)^{-M})$ and $0 \le \psi(x) - \theta(x) = O(\sqrt{x}\log x)$ for $\theta(x) = \sum_{p \le x} \log p$, we get $\theta(x) - x = O_M(x / (\log x)^M)$ for every $M \ge 0$. Abel summation for $\pi(x)$ and integration by parts for $\li(x)$ yield, for all $x \ge 2$,
\[
  \pi(x) - \li(x) = \frac{\theta(x) - x}{\log x} + \frac{2}{\log 2} + \int_2^x \frac{\theta(t) - t}{t (\log t)^2}\,dt.
\]
Splitting at $\sqrt{x}$: on $[2, \sqrt{x}]$, Chebyshev's bound $|\theta(t) - t| \le (\log 4 + 1) t$ contributes $O(\sqrt{x})$; on $[\sqrt{x}, x]$, $\log t \ge \frac{1}{2}\log x$ and $|\theta(t) - t| \le C_M' t / (\log t)^M$ contribute $O_M(x / (\log x)^M)$. Combining terms proves~\eqref{eq:pnt-all-orders}.
\end{proof}

\section{Part I: Prime Indicator, Prime-Counting Series, and Prime Partitions}\label{sec:part1}

We first establish the autonomous simple-pole Borel--Stokes--Vandermonde criterion and apply it to prove the $\pi(n)$ half of Theorem~\ref{thm:pak-2-5} together with all four parts of Theorem~\ref{thm:prime-corollaries}.

\subsection{The autonomous simple-pole Borel--Stokes--Vandermonde criterion}

For $\theta_0 \in (0, \pi/2)$, $\varepsilon > 0$, and $0 < \omega_0 < \omega_1 < \cdots \to +\infty$, set the open punctured wedge $W_{\theta_0, \varepsilon} := \{\xi \in \C : |\xi| < \varepsilon \text{ or } (\Re \xi > 0 \text{ and } |\Im \xi| < (\tan \theta_0)\Re \xi)\}$. A function $f : \R \to \C$ has formal series $\widehat{S} = \sum_{k=0}^\infty s_k w^k \in \C[[w]]$ as its \emph{all-orders $1/u$ asymptotic expansion} ($f(u) \sim \widehat{S}(1/u)$ as $u \to +\infty$) if for every $M \ge 0$, $\bigl|f(u) - \sum_{k=0}^{M-1} s_k u^{-k}\bigr| = O_M(u^{-M})$ for large $u \in \R$. Define the formal derivation $d_u := -w^2 \frac{d}{dw}$ on $\C[[w]]$ ($d_u(w^k) = -k w^{k+1}$).

\begin{theorem}[Autonomous Simple-Pole Borel--Stokes--Vandermonde Criterion]\label{thm:simple-pole-bsv}
Let $0 < \theta < \theta_0 < \pi/2$, $\varepsilon > 0$, and $0 < \omega_0 < \omega_1 < \cdots \to +\infty$. Suppose $\phi : \C \to \C$ is holomorphic on $W_{\theta_0, \varepsilon} \setminus \{\omega_m : m \ge 0\}$ such that:
\begin{enumerate}[(1)]
  \item each $\omega_m$ is a simple pole of $\phi$ with nonzero residue $r_m := \Res_{\xi = \omega_m} \phi(\xi) \neq 0$;
  \item along both flanking rays $e^{\pm i\theta}\R_{\ge 0}$, $\phi$ is of exponential type: there exist $C > 0$ and $A \in \R$ with $|\phi(s e^{\pm i\theta})| \le C e^{A s}$ for all $s \ge 0$.
\end{enumerate}
Let $\widehat{g}(w) := \sum_{k=0}^\infty \phi^{(k)}(0)\, w^{k+1} \in w\,\C[[w]]$ be the formal Laplace series of $\phi$. If a smooth function $g : \R \to \C$ satisfies $g^{(j)}(u) \sim (d_u^j \widehat{g})(1/u)$ as $u \to +\infty$ for every $j \ge 0$, then $g$ satisfies no nonzero autonomous polynomial ODE over $\C$: for every $r \ge 0$ and $P \in \C[Y_0, \dots, Y_r]$,
\[
  \Bigl(\forall^{\infty} u \in \R,\ P\bigl(g(u), g'(u), \dots, g^{(r)}(u)\bigr) = 0\Bigr) \implies P = 0.
\]
\end{theorem}

\begin{proof}
Suppose for contradiction that some nonzero polynomial vanishes on $(g(u), \dots, g^{(r)}(u))$ for all sufficiently large $u$. Because the relation $f \sim \widehat{S}(1/u)$ is compatible with sums and products and uniquely determines every coefficient of $\widehat{S}$, evaluating on $g^{(j)} \sim (d_u^j \widehat{g})(1/u)$ produces a nonzero formal annihilator in $\C[Y_0, \dots, Y_r]$ satisfying
\begin{equation}\label{eq:bsv-formal}
  P\bigl(\widehat{g}, d_u \widehat{g}, \dots, d_u^r \widehat{g}\bigr) = 0 \qquad \text{in } \C[[w]].
\end{equation}
Choose $P \in \C[Y_0, \dots, Y_r] \setminus \{0\}$ of minimal total degree $D$ among all nonzero polynomials satisfying the formal relation~\eqref{eq:bsv-formal}. Necessarily $D \ge 1$, since no nonzero constant annihilates~\eqref{eq:bsv-formal}.

\emph{Step 1 (Lateral Laplace sums).}
For $u > A/\cos\theta$, define the two lateral Laplace transforms along the flanking rays $e^{\pm i\theta}\R_{\ge 0}$:
\[
  g_\pm(u) := \int_0^\infty e^{-u s e^{\pm i\theta}}\, \phi\bigl(s e^{\pm i\theta}\bigr)\, e^{\pm i\theta}\,ds.
\]
Differentiating under the integral sign gives $g_\pm^{(j)}(u) = \int_0^\infty e^{-u\xi} (-\xi)^j \phi(\xi)\,d\xi$ along $e^{\pm i\theta}\R_{\ge 0}$. By Watson's lemma (expanding $\phi(\xi) = \sum_{k=0}^{M-1} \frac{\phi^{(k)}(0)}{k!} \xi^k + O(|\xi|^M)$ on $|\xi| < \varepsilon/2$ and integrating $\int_0^\infty e^{-u\xi}\xi^k\,d\xi = k!/u^{k+1}$), both $g_+$ and $g_-$ satisfy $g_\pm^{(j)}(u) \sim (d_u^j \widehat{g})(1/u)$ for every $j \ge 0$.

Furthermore, on each flanking ray $d_\pm = e^{\pm i\theta}$, the class of Laplace transforms of analytic functions of exponential type on a star domain containing $d_\pm \R_{\ge 0}$ (with constants adjoined) is closed under multiplication via Borel convolution $(\Phi_1 * \Phi_2)(\xi) = \int_0^\xi \Phi_1(\tau)\Phi_2(\xi - \tau)\,d\tau$ and under differentiation via $\Phi(\xi) \mapsto -\xi \Phi(\xi)$, and the formal-expansion homomorphism sends Borel convolution to Cauchy product in $\C[[w]]$. Because a Borel minor $\Psi$ analytic at $0$ whose formal series $\sum \Psi^{(k)}(0) w^{k+1}$ vanishes identically must vanish identically on its connected domain by the identity theorem, writing $P(g_\pm(u), \dots, g_\pm^{(r)}(u)) = c_0 + \cL_{d_\pm}[\Psi_P](u)$ for the corresponding polynomial convolution minor $\Psi_P$ shows that~\eqref{eq:bsv-formal} forces $c_0 = 0$ and $\Psi_P \equiv 0$, so that
\begin{equation}\label{eq:bsv-both-zero}
  P\bigl(g_+(u), \dots, g_+^{(r)}(u)\bigr) = 0 \quad \text{and} \quad P\bigl(g_-(u), \dots, g_-^{(r)}(u)\bigr) = 0
\end{equation}
for all sufficiently large real $u$.

\emph{Step 2 (Exact Cauchy residue Stokes jump).}
For any integer $n \ge 0$, set $R_n := \frac{1}{2}(\omega_n + \omega_{n+1})$, so the open triangle $T_n := \{\xi \in \C : 0 < \Re \xi < R_n,\ |\Im \xi| < (\tan\theta)\Re \xi\}$ contains precisely the simple poles $\omega_0, \dots, \omega_n$ and no others on $\overline{T_n}$. Applying Cauchy's residue theorem to $\xi \mapsto e^{-u\xi}(-\xi)^j \phi(\xi)$ on $\partial T_n$ and bounding the ray tails beyond $R_n/\cos\theta$ and the vertical segment at $\Re \xi = R_n$ yields, for every $j \ge 0$ and sufficiently large $u$,
\begin{equation}\label{eq:bsv-jump}
  g_-^{(j)}(u) - g_+^{(j)}(u) = 2\pi i \sum_{k=0}^{n} r_k\, (-\omega_k)^j\, e^{-\omega_k u} + O_{n,j}\bigl(e^{-R_n u}\bigr).
\end{equation}

\emph{Step 3 (Frequency derivations and strong induction).}
For $\omega \in \C$, define the linear derivation $D_\omega Q := \sum_{j=0}^{r} (-\omega)^j \partial_{Y_j} Q$ on $\C[Y_0, \dots, Y_r]$. If $D_\omega Q = 0$, then for every $x \in \C^{r+1}$ and $s \in \C$, the polynomial $s \mapsto Q(x + s v_\omega)$ (with $v_\omega := ((-\omega)^j)_{j=0}^r$) has identically zero derivative $(D_\omega Q)(x + s v_\omega) = 0$, so $Q(x + s v_\omega) = Q(x)$ identically.

We prove by strong induction on $m \ge 0$ that $D_{\omega_m} P = 0$ identically in $\C[Y_0, \dots, Y_r]$. Fix $m \ge 0$ and assume $D_{\omega_k} P = 0$ for all $0 \le k < m$. Set $x_\pm(u) := (g_\pm^{(j)}(u))_{j=0}^r$ and
\[
  \widetilde{x}_m(u) := x_+(u) + \sum_{k=0}^{m-1} 2\pi i r_k e^{-\omega_k u}\, v_{\omega_k}.
\]
By shift invariance for $D_{\omega_0} P = \dots = D_{\omega_{m-1}} P = 0$, we have $P(\widetilde{x}_m(u)) = P(x_+(u)) = 0$ for all large $u$. By~\eqref{eq:bsv-jump} with $n = m$,
\[
  x_-(u) - \widetilde{x}_m(u) = 2\pi i r_m e^{-\omega_m u}\, v_{\omega_m} + O_m\bigl(e^{-R_m u}\bigr),
\]
where $R_m > \omega_m$, $x_+(u) = O(1)$, and $\widetilde{x}_m(u) - x_+(u) = O(e^{-\omega_0 u})$. Expanding $P(x_-(u)) - P(\widetilde{x}_m(u)) = 0$ to first order around $\widetilde{x}_m(u)$ gives
\[
  0 = 2\pi i r_m e^{-\omega_m u}\, (D_{\omega_m} P)\bigl(\widetilde{x}_m(u)\bigr) + O_m\bigl(e^{-\min(R_m,\, 2\omega_m) u}\bigr).
\]
Dividing by $2\pi i r_m e^{-\omega_m u}$ (using $r_m \neq 0$) and comparing $(D_{\omega_m} P)(\widetilde{x}_m(u))$ with $(D_{\omega_m} P)(x_+(u))$ (which differ by $O(e^{-\omega_0 u})$) yields
\[
  (D_{\omega_m} P)\bigl(g_+(u), \dots, g_+^{(r)}(u)\bigr) = O_m\bigl(e^{-\delta_m u}\bigr), \qquad \delta_m := \min\bigl(\omega_0,\, R_m - \omega_m,\, \omega_m\bigr) > 0.
\]
Hence $u \mapsto (D_{\omega_m} P)(g_+(u), \dots, g_+^{(r)}(u))$ decays faster than $u^{-N}$ for every $N \ge 0$, forcing the formal identity $(D_{\omega_m} P)(\widehat{g}, \dots, d_u^r \widehat{g}) = 0$ in $\C[[w]]$. Since $\deg(D_{\omega_m} P) < D$, minimality of $D$ immediately forces $D_{\omega_m} P = 0$ identically.

\emph{Step 4 (Vandermonde collapse).}
Evaluating $D_{\omega_m} P = \sum_{j=0}^r (-\omega_m)^j \partial_{Y_j} P = 0$ at the $r + 1$ distinct frequencies $\omega_0 < \omega_1 < \dots < \omega_r$ yields a homogeneous linear system with invertible Vandermonde matrix $V = ((-\omega_m)^j)_{0 \le m, j \le r}$ ($\det V = \prod_{0 \le a < b \le r} (\omega_a - \omega_b) \neq 0$). Hence $\partial_{Y_j} P = 0$ for every $0 \le j \le r$, so $P$ is constant, contradicting $D \ge 1$.
\end{proof}

\begin{remark}[Exponential shift elimination]\label{rem:exp-shift}
For prime partitions below, Proposition~\ref{prop:autonomous-transfer} with $k = 1$ gives $g(u) = e^{-u} H(e^{-e^{-u}})$, whereas the natural Borel-summable scale is $f(u) = e^{-2u} H(e^{-e^{-u}}) = e^{-u} g(u)$, i.e.\ $g(u) = e^u f(u)$. If $g$ satisfies a nonzero autonomous ODE $P(g, \dots, g^{(r)}) = 0$, writing $P = P_{\mathrm{top}} + P_{\mathrm{low}}$ with top homogeneous part $P_{\mathrm{top}} \neq 0$ of degree $D \ge 1$, substituting $g^{(j)}(u) = e^u \sum_{s=0}^j \binom{j}{s} f^{(s)}(u)$, and dividing by $e^{D u}$ yields $\widetilde{P}_{\mathrm{top}}(f, \dots, f^{(r)}) := P_{\mathrm{top}}\bigl(\sum_{s \le j} \binom{j}{s} f^{(s)}\bigr) = O(e^{-u})$, hence vanishing formally on $\widehat{f}$. Since $Y_j \mapsto \sum_{s=0}^j \binom{j}{s} Z_s$ is invertible over $\C$, $\widetilde{P}_{\mathrm{top}} \neq 0$, contradicting Theorem~\ref{thm:simple-pole-bsv} (at the formal level~\eqref{eq:bsv-formal}). Alternatively, Proposition~\ref{prop:autonomous-transfer} with $k = 2$ yields an autonomous ODE directly for $f$. In Lean~4, \leanid{no_autonomous_ade_of_exp_mul_asymp} formalizes this homogeneous top-degree elimination.
\end{remark}

\subsection{Proof for \texorpdfstring{$\sum_p q^p$}{sum q\^{}p}, \texorpdfstring{$\sum \pi(n) q^n$}{sum pi(n) q\^{}n}, and \texorpdfstring{$\sum_{n \ge 2} q^n / \log n$}{sum q\^{}n / log n}}

We unify the prime indicator $I_{\mathrm{prime}}(q)$ and the smooth logarithmic series $L_{\log}(q) = \sum_{n \ge 2} q^n/\log n$ through a single moment-tower lemma.

\begin{lemma}[Abel summation, moment tower, and $\Gamma(1-\xi)$ asymptotics]\label{lem:li-gamma-asymp}
Let $a : \N \to \R$ be bounded with $a(0) = a(1) = 0$, let $S(n) := \sum_{k=0}^n a(k)$, and suppose $A(x) := S(\lfloor x \rfloor)$ satisfies the all-orders $\li$-approximation
\begin{equation}\label{eq:approx-li}
  |A(x) - \li(x)| \le \frac{C_M\, x}{(\log x)^M} \qquad (\forall M \ge 0,\ x \gg_M 1).
\end{equation}
Set $g(u) := e^{-u} \sum_{n=2}^{\infty} a(n) e^{-n e^{-u}}$. Then $g \in C^\infty(\R)$ and for every derivative order $j \ge 0$,
\begin{equation}\label{eq:gamma-asymp}
  g^{(j)}(u) \sim \bigl(d_u^j \widehat{g}\bigr)(1/u) \qquad (u \to +\infty),
\end{equation}
where $\widehat{g}(w) = \sum_{k=0}^\infty \Phi^{(k)}(0)\, w^{k+1}$ is the formal Laplace series of $\Phi(\xi) := \Gamma(1 - \xi)$.
\end{lemma}

\begin{proof}
Write $t = e^{-u} > 0$. Summing by parts on $[2, \infty)$ (via $t \int_n^{n+1} S(n) e^{-tx}\,dx = S(n)(e^{-tn} - e^{-t(n+1)})$) yields $g(u) = e^{-2u} \int_2^\infty A(x)\, e^{-e^{-u} x}\,dx$. For any measurable $B : (2, \infty) \to \R$ with $|B(x)| \le K_0 x$, define the scaled moment tower
\[
  \mathcal{M}_k[B](u) := e^{-(k+2)u} \int_2^\infty B(x)\, x^k\, e^{-e^{-u} x}\,dx \qquad (k \ge 0).
\]
Differentiating under the integral sign gives $\frac{d}{du} \mathcal{M}_k[B](u) = -(k+2)\mathcal{M}_k[B](u) + \mathcal{M}_{k+1}[B](u)$, so $\frac{d^j}{du^j} \mathcal{M}_0[B](u) = \sum_{k=0}^j \alpha_{j,k}\, \mathcal{M}_k[B](u)$ with universal integer coefficients $\alpha_{j,k}$ independent of $B$.

\emph{Step 1 (Replacement of $A$ by $\li$).}
Take $B = A - \li$. Fix $k, M \ge 0$; by~\eqref{eq:approx-li}, $|B(x)| \le C_M x / (\log x)^M$ for $x \ge X_M$. For $u > 2 \log X_M$, split $\int_2^\infty$ at $e^{u/2}$: on $(2, e^{u/2}]$, $|B(x)| \le K_0 x$ gives $e^{-(k+2)u}\int_2^{e^{u/2}} K_0 x^{k+1}\,dx \le K_0 e^{-(k+2)u/2} = O_M(u^{-M})$; on $(e^{u/2}, \infty)$, $\log x > u/2$ gives
\[
  e^{-(k+2)u} \int_{e^{u/2}}^\infty |B(x)| x^k e^{-e^{-u} x}\,dx
  \le \frac{2^M C_M}{u^M}\, e^{-(k+2)u} \int_0^\infty x^{k+1} e^{-e^{-u} x}\,dx
  = \frac{2^M C_M (k+1)!}{u^M}.
\]
Hence every derivative $\frac{d^j}{du^j}(\mathcal{M}_0[A](u) - \mathcal{M}_0[\li](u)) = O_{j,M}(u^{-M})$ as $u \to +\infty$.

\emph{Step 2 (Integration by parts and Fubini swap to $\Gamma(1-\xi)$).}
Since $\li(2) = 0$ and $\li'(x) = (\log x)^{-1}$, integration by parts gives $\mathcal{M}_0[\li](u) = e^{-u} \int_2^\infty \frac{e^{-e^{-u} x}}{\log x}\,dx$. Inserting $\frac{1}{\log x} = \int_0^{1/2} x^{-\xi}\,d\xi + \frac{x^{-1/2}}{\log x}$ ($x > 1$) splits $\mathcal{M}_0[\li](u) = I_{\mathrm{main}}(u) - I_{\mathrm{comp}}(u) + I_{\mathrm{rem}}(u)$, where
\begin{align*}
  I_{\mathrm{main}}(u) &:= e^{-u} \int_0^\infty \left(\int_0^{1/2} x^{-\xi}\,d\xi\right) e^{-e^{-u} x}\,dx, \qquad
  I_{\mathrm{comp}}(u) := e^{-u} \int_0^2 \left(\int_0^{1/2} x^{-\xi}\,d\xi\right) e^{-e^{-u} x}\,dx,
\end{align*}
and $I_{\mathrm{rem}}(u) := e^{-u} \int_2^\infty \frac{x^{-1/2}}{\log x} e^{-e^{-u} x}\,dx$. By the same moment-tower recurrences, $|I_{\mathrm{comp}}^{(j)}(u)| = O_j(e^{-u})$ (compact support $(0, 2]$) and $|I_{\mathrm{rem}}^{(j)}(u)| = O_j(e^{-u/2})$ (using $e^{-(k+1)u} \int_0^\infty x^{k-1/2} e^{-e^{-u} x}\,dx = \Gamma(k + \frac{1}{2}) e^{-u/2}$). For $I_{\mathrm{main}}$, Tonelli's theorem swaps the positive integrals and evaluates $\int_0^\infty x^{-\xi} e^{-e^{-u} x}\,dx = e^{(1-\xi)u} \Gamma(1 - \xi)$ for $\xi \in [0, 1/2]$, giving
\[
  I_{\mathrm{main}}(u) = \int_0^{1/2} \Gamma(1 - \xi)\, e^{-u\xi}\,d\xi.
\]
Differentiating $j$ times, expanding $\Gamma(1-\xi) = \sum_{k=0}^{M-1} \frac{\Phi^{(k)}(0)}{k!}\xi^k + O_M(\xi^M)$ on $[0, 1/2]$, and integrating termwise (with tail $\int_{1/2}^\infty \xi^{k+j} e^{-u\xi}\,d\xi = O_{k,j}(e^{-u/2})$) matches $(d_u^j \widehat{g})(1/u)$ to every order $O_{j,M}(u^{-M})$.
\end{proof}

\begin{proof}[Proof of the $\pi(n)$ half of Theorem~\ref{thm:pak-2-5} and parts~(1)--(2) of Theorem~\ref{thm:prime-corollaries}]
The Borel kernel $\Phi(\xi) = \Gamma(1 - \xi)$ is meromorphic on $\C$ with simple poles on $(0, \infty)$ precisely at $\omega_m = m + 1$ ($m \ge 0$), having nonzero residues $\Res_{\xi = m + 1} \Gamma(1 - \xi) = -\Res_{s = -m} \Gamma(s) = (-1)^{m+1}/m! \neq 0$. Along the flanking rays $\xi = s e^{\pm i\pi/4}$ ($s \ge 0$), Euler's reflection identity $\Gamma(1-\xi) = \frac{\pi}{\sin(\pi\xi)\Gamma(\xi)}$ shows that $\Phi$ is bounded (exponential type $0$; indeed $|\Gamma(1 - s e^{\pm i\pi/4})| = O(e^{-\frac{\pi}{2\sqrt{2}} s})$). Thus $\Phi(\xi) = \Gamma(1-\xi)$ satisfies all hypotheses of Theorem~\ref{thm:simple-pole-bsv} with $\theta = \pi/4$, $\theta_0 = \pi/3$, $\varepsilon = 1/2$.

\begin{enumerate}[(a)]
  \item \emph{Prime indicator $I_{\mathrm{prime}}(q)$ and $\pi(n)$ series $\Pi(q)$:} Taking $a(n) = \one_{\text{$n$ prime}}$ gives $S(\lfloor x \rfloor) = \pi(x)$, which satisfies~\eqref{eq:approx-li} by Proposition~\ref{prop:pnt-unconditional}. By Proposition~\ref{prop:autonomous-transfer} ($k = 1$), Lemma~\ref{lem:li-gamma-asymp}, and Theorem~\ref{thm:simple-pole-bsv}, $I_{\mathrm{prime}}(q)$ is unconditionally D-transcendental over $\C(q)$. By Lemma~\ref{lem:pi-indicator-equiv}, $\Pi(q) = \sum_{n \ge 0} \pi(n) q^n$ is unconditionally D-transcendental over $\C(q)$.
  \item \emph{Smooth logarithmic series $L_{\log}(q) = \sum_{n \ge 2} q^n/\log n$:} Taking $a(n) = (\log n)^{-1}$ for $n \ge 2$, monotonicity of $(\log t)^{-1}$ yields $\bigl|\sum_{2 \le n \le x} (\log n)^{-1} - \li(x)\bigr| \le (\log 2)^{-1} = O(1)$ for all $x \ge 2$, which satisfies~\eqref{eq:approx-li} trivially without any PNT input. Proposition~\ref{prop:autonomous-transfer}, Lemma~\ref{lem:li-gamma-asymp}, and Theorem~\ref{thm:simple-pole-bsv} immediately give unconditional D-transcendence of $L_{\log}(q)$ over $\C(q)$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Proof for prime partitions \texorpdfstring{$\prod_p (1 - q^p)^{-1}$}{prod (1 - q\^{}p)\^{}(-1)} and distinct-prime partitions \texorpdfstring{$\prod_p (1 + q^p)$}{prod (1 + q\^{}p)}}

We now prove parts~(3) and~(4) of Theorem~\ref{thm:prime-corollaries}.

\begin{lemma}[Borel kernel $\Phi_{\mathrm{part}}(\xi) = \zeta(2 - \xi)\Gamma(2 - \xi)$ and asymptotics of $H_P$]\label{lem:prime-part-borel}
Define the meromorphic function
\begin{equation}\label{eq:phi-part}
  \Phi_{\mathrm{part}}(\xi) := \zeta(2 - \xi)\,\Gamma(2 - \xi) = \pi (2\pi)^{1 - \xi} \csc\!\left(\frac{\pi(\xi - 1)}{2}\right) \zeta(\xi - 1).
\end{equation}
\begin{enumerate}[(1)]
  \item On $\Re \xi > 0$, $\Phi_{\mathrm{part}}$ has exclusively simple poles, located at the strictly increasing sequence
  \[
    \omega_{\mathrm{part}} = (1, 2, 3, 5, 7, 9, \dots), \qquad \omega_{\mathrm{part}}(0) = 1,\ \omega_{\mathrm{part}}(1) = 2,\ \omega_{\mathrm{part}}(k + 2) = 2k + 3,
  \]
  with all residues nonzero:
  \begin{equation}\label{eq:res-part}
    \Res_{\xi = 1} \Phi_{\mathrm{part}} = -1, \qquad
    \Res_{\xi = 2} \Phi_{\mathrm{part}} = \frac{1}{2}, \qquad
    \Res_{\xi = 2k+3} \Phi_{\mathrm{part}} = (-1)^{k+1} 2 (2\pi)^{-(2k+2)} \zeta(2k + 2) = -\frac{B_{2k+2}}{(2k+2)!}.
  \end{equation}
  In particular, every even integer $\xi = 2k + 4$ ($k \ge 0$) is a regular (analytic) point of $\Phi_{\mathrm{part}}$.
  \item Along the flanking rays $e^{\pm i\pi/4}\R_{\ge 0}$, $\Phi_{\mathrm{part}}$ has exponential type (bounded by $C e^{A s}$).
  \item Let $f_{\mathrm{part}}(u) := e^{-2u} H_P(e^{-e^{-u}}) = e^{-2u} \sum_{p} \frac{p e^{-p e^{-u}}}{1 - e^{-p e^{-u}}}$. Under~\eqref{eq:pnt-all-orders}, $f_{\mathrm{part}}^{(j)}(u) \sim (d_u^j \widehat{f}_{\mathrm{part}})(1/u)$ as $u \to +\infty$ for every $j \ge 0$, where $\widehat{f}_{\mathrm{part}}(w) = \sum_{k=0}^\infty \Phi_{\mathrm{part}}^{(k)}(0)\, w^{k+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(1).}
The second equality in~\eqref{eq:phi-part} is Riemann's functional equation $\zeta(1-s) = 2 (2\pi)^{-s} \cos(\frac{\pi s}{2}) \Gamma(s)\zeta(s)$ at $s = \xi - 1$, combined with Euler's reflection formula $\Gamma(\xi - 1)\Gamma(2 - \xi) = \pi / \sin(\pi(\xi - 1))$ and the double-angle identity $\sin(\pi(\xi - 1)) = 2 \sin(\frac{\pi(\xi-1)}{2}) \cos(\frac{\pi(\xi-1)}{2})$. For $\Re \xi < 2$, the left form $\zeta(2 - \xi)\Gamma(2 - \xi)$ has only the simple pole of $\zeta(2-\xi)$ at $\xi = 1$ with residue $(-1)\Gamma(1) = -1$. For $\Re \xi > 1$, the right form is meromorphic with poles strictly where $\sin(\frac{\pi(\xi-1)}{2}) = 0$ (i.e.\ odd integers $\xi = 2k + 3$, $k \ge 0$) or at the simple pole of $\zeta(\xi - 1)$ at $\xi = 2$ (where $\sin(\pi/2) = 1$, giving residue $\pi (2\pi)^{-1} = \frac{1}{2}$). At even integers $\xi = 2k + 4$ ($k \ge 0$), $\sin(\frac{\pi(2k+3)}{2}) = (-1)^{k+1} \neq 0$ and $\zeta(2k+3)$ is analytic, so the trivial zeros of $\zeta$ cancel the poles of $\Gamma$. At odd integers $\xi = 2k + 3$, $\Res_{\xi=2k+3} \csc(\frac{\pi(\xi-1)}{2}) = (-1)^{k+1} \frac{2}{\pi}$, giving $\Res_{\xi = 2k+3} \Phi_{\mathrm{part}} = (-1)^{k+1} 2 (2\pi)^{-(2k+2)} \zeta(2k+2) \neq 0$ (since $\zeta(2k+2) > 0$), which equals $-B_{2k+2}/(2k+2)!$ by Euler's formula.

\emph{Part~(2).}
On $\xi = s e^{\pm i\pi/4}$ with $s \ge 4$, we have $\Re(\xi - 1) = \frac{s}{\sqrt{2}} - 1 \ge \sqrt{2}$, so $|\zeta(\xi - 1)| \le \zeta(\sqrt{2}) < \infty$; meanwhile $|\sin(\frac{\pi(\xi-1)}{2})| \ge \frac{1}{2}\sinh(\frac{\pi s}{2\sqrt{2}}) \ge c_1 e^{\frac{\pi s}{2\sqrt{2}}}$ and $|(2\pi)^{1-\xi}| = (2\pi)^{1 - s/\sqrt{2}}$. Thus $|\Phi_{\mathrm{part}}(s e^{\pm i\pi/4})|$ decays exponentially as $s \to +\infty$, hence is of exponential type on $e^{\pm i\pi/4}\R_{\ge 0}$.

\emph{Part~(3).}
Set $h_I(v) := e^{-2v} \sum_{p} p e^{-p e^{-v}}$. Notice that for $g(v) = e^{-v} \sum_p e^{-p e^{-v}}$ (Lemma~\ref{lem:li-gamma-asymp}), differentiating gives $g'(v) = -g(v) + h_I(v)$, so $h_I(v) = g'(v) + g(v)$. By Lemma~\ref{lem:li-gamma-asymp}, $h_I^{(j)}(v)$ has the all-orders $1/v$-expansion of $d_u^j(d_u \widehat{g} + \widehat{g})$, whose Borel transform is $(1 - \xi)\Gamma(1 - \xi) = \Gamma(2 - \xi)$.

Expanding $(1 - e^{-p e^{-u}})^{-1} = \sum_{m=1}^\infty e^{-(m-1) p e^{-u}}$ yields the exact Dirichlet-shift representation
\begin{equation}\label{eq:fpart-sum}
  f_{\mathrm{part}}(u) = \sum_{m=1}^{\infty} m^{-2}\, h_I(u - \log m).
\end{equation}
Since $h_I$ and all its derivatives $h_I^{(j)}$ are uniformly bounded on $\R$ (indeed $|h_I^{(j)}(v)| \le B_j$ for all $v \in \R$ by the exponential damping $e^{-2 e^{-v}}$ as $v \to -\infty$ and the $O(1/v)$ asymptotic as $v \to +\infty$), splitting~\eqref{eq:fpart-sum} at $m \le e^{u/2}$ shows that the tail $\sum_{m > e^{u/2}} m^{-2} h_I^{(j)}(u - \log m)$ is $O_j(e^{-u/2})$. On the head $1 \le m \le e^{u/2}$, we have $u - \log m \ge u/2$, so inserting the integral representation $h_I(v) = \int_0^{1/2} \Gamma(2 - \xi) e^{-v\xi}\,d\xi + E(v)$ (where $|E^{(j)}(v)| = O_{j,M}(v^{-M})$ uniformly for $v \ge u/2$) produces
\[
  \sum_{1 \le m \le e^{u/2}} m^{-2} \int_0^{1/2} \Gamma(2 - \xi)\, e^{-(u - \log m)\xi}\,d\xi
  = \int_0^{1/2} \left(\sum_{1 \le m \le e^{u/2}} m^{-(2-\xi)}\right) \Gamma(2 - \xi)\, e^{-u\xi}\,d\xi.
\]
For $\xi \in [0, 1/2]$, the tail $\sum_{m > e^{u/2}} m^{-(2-\xi)} \le \sum_{m > e^{u/2}} m^{-3/2} = O(e^{-u/4})$ is exponentially small, while $\sum_{m=1}^\infty m^{-(2-\xi)} = \zeta(2 - \xi)$. Therefore $f_{\mathrm{part}}^{(j)}(u)$ agrees to every order $O_{j,M}(u^{-M})$ with $\frac{d^j}{du^j} \int_0^{1/2} \Phi_{\mathrm{part}}(\xi) e^{-u\xi}\,d\xi$, matching $(d_u^j \widehat{f}_{\mathrm{part}})(1/u)$.
\end{proof}

\begin{proof}[Proof of parts~(3) and~(4) of Theorem~\ref{thm:prime-corollaries}]
For $P_{\mathrm{prime}}(q) = \prod_p (1 - q^p)^{-1}$: by Proposition~\ref{prop:autonomous-transfer} ($k = 2$, or $k = 1$ with Remark~\ref{rem:exp-shift}), Lemma~\ref{lem:prime-part-borel}, and Theorem~\ref{thm:simple-pole-bsv}, $H_P(q)$ is unconditionally D-transcendental over $\C(q)$. By Lemma~\ref{lem:log-deriv-euler}, the literal Euler product $P_{\mathrm{prime}}(q)$ is unconditionally D-transcendental over $\C(q)$.

For $Q_{\mathrm{prime}}(q) = \prod_p (1 + q^p)$: by Lemma~\ref{lem:log-deriv-euler}, $H_Q(q) = H_P(q) - 2 H_P(q^2)$, so its scaled readout $f_{\mathrm{dist}}(u) := e^{-2u} H_Q(e^{-e^{-u}})$ satisfies the exact shift identity
\[
  f_{\mathrm{dist}}(u) = f_{\mathrm{part}}(u) - \frac{1}{2}\, f_{\mathrm{part}}(u - \log 2).
\]
Since shifting $u \mapsto u - \log 2$ multiplies the Laplace integrand $e^{-u\xi} \Phi_{\mathrm{part}}(\xi)$ by $e^{\xi\log 2} = 2^\xi$, Lemma~\ref{lem:prime-part-borel}(3) implies that $f_{\mathrm{dist}}^{(j)}(u)$ matches the formal Laplace series of
\[
  \Phi_{\mathrm{dist}}(\xi) := \bigl(1 - 2^{\xi - 1}\bigr)\, \Phi_{\mathrm{part}}(\xi)
\]
to all orders $u^{-M}$. The factor $1 - 2^{\xi - 1}$ vanishes simply at $\xi = 1$, removing the simple pole of $\Phi_{\mathrm{part}}$ at $\xi = 1$ with analytic limit $\Phi_{\mathrm{dist}}(1) = \log 2$, while at every remaining pole $\omega_Q(m) = \omega_{\mathrm{part}}(m + 1) \in \{2, 3, 5, 7, \dots\}$ we have $1 - 2^{\omega_Q(m) - 1} \le -1 \neq 0$, preserving simple poles with nonzero residues $(1 - 2^{\omega_Q(m) - 1})\,\Res_{\xi = \omega_Q(m)} \Phi_{\mathrm{part}}$. Since $|1 - 2^{\xi - 1}| \le 1 + 2^{s/\sqrt{2}}$ has exponential type along $e^{\pm i\pi/4}\R_{\ge 0}$, $\Phi_{\mathrm{dist}}$ satisfies all hypotheses of Theorem~\ref{thm:simple-pole-bsv}. Hence $H_Q(q)$, and by Lemma~\ref{lem:log-deriv-euler} the literal Euler product $Q_{\mathrm{prime}}(q)$, are unconditionally D-transcendental over $\C(q)$.
\end{proof}

\section{Part II (Pillar 1): Valley Integrals and Exact Exponential-Integral Stokes Relation for \texorpdfstring{$\sum_{n \ge 1} p_n q^n$}{sum p\_n q\^{}n}}\label{sec:part2-stokes}

We now turn to the centerpiece of the paper: the unconditional proof of the $n$-th prime half of Pak's Conjecture~2.5 ($F_{\mathrm{nth}}(q) = \sum_{n=1}^\infty p_n q^n$).

\subsection{Quantitative inversion of PNT and the D-algebraic continuous control}

By~\eqref{eq:pnt-all-orders}, $\pi(x)\sim\li(x)\sim x/\log x$. Hence $\pi(n^2)>n$ for all sufficiently large $n$, giving $p_n=O(n^2)$ and absolute convergence of $F_{\mathrm{nth}}$ on $|q|<1$.

Because $\li : [2, \infty) \to [0, \infty)$ is strictly increasing and $C^\infty$ with $\li(2) = 0$ and $\li'(x) = (\log x)^{-1} > 0$, it has a smooth inverse $\li^{-1} : [0, \infty) \to [2, \infty)$ satisfying $(\li^{-1})'(v) = \log(\li^{-1}(v))$.

\begin{lemma}[Quantitative inversion of all-orders PNT and D-algebraicity of the smooth prototype]\label{lem:smooth-control}
\leavevmode
\begin{enumerate}[(1)]
  \item Under~\eqref{eq:pnt-all-orders}, for every $M \ge 0$ there exists $C_M > 0$ such that
  \begin{equation}\label{eq:pn-invli}
    \bigl|p_n - \li^{-1}(n)\bigr| \le \frac{C_M\, n}{(\log n)^M} \qquad \text{for all sufficiently large } n \ge 2.
  \end{equation}
  \item The normalized continuous inverse-$\li$ function $S(u) := e^{-u}\li^{-1}(e^u)$ ($u \in \R$) satisfies $S(u) + S'(u) = u + \log S(u)$ and the exact autonomous second-order polynomial ODE $S S'' + S S' - S - S' = 0$ of~\eqref{eq:S-dalg}.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), evaluating~\eqref{eq:pnt-all-orders} at $x = p_n$ (with $M + 2$ in place of $M$) and using $\pi(p_n) = n$, $p_n \ge n + 1$, and $p_n/\log p_n\sim n$ yields $|\li(p_n) - n| \le C_{M+1}' n / (\log n)^{M+1}$. For any $2 \le a, b \le B$, the mean value theorem for $\li$ gives $|a - b| \le (\log B)|\li(a) - \li(b)|$. Taking $a = p_n$, $b = \li^{-1}(n)$, and $B=n^2$ for sufficiently large $n$ (both $\li(n^2)$ and $\pi(n^2)$ exceed $n$) yields~\eqref{eq:pn-invli}.

For~(2), differentiating $S(u) = e^{-u} \li^{-1}(e^u)$ using $(\li^{-1})'(e^u) = \log(\li^{-1}(e^u)) = u + \log S(u)$ gives $S'(u) = -S(u) + u + \log S(u)$. Differentiating once more gives $S'' = -S' + 1 + S'/S$, i.e.\ $S S'' + S S' - S - S' = 0$.
\end{proof}

As explained in Section~\ref{subsec:contrast}, Lemma~\ref{lem:smooth-control}(2) shows that the D-transcendence of $F_{\mathrm{nth}}(q)$ cannot be detected by the algebraic ODE of $\li^{-1}$ alone: it must emerge from the Laplace--Gamma smoothing of $\li^{-1}$ along $t = e^{-u}$, to which we now pass.

\subsection{Complex exponential integrals, valley contours, and exact Stokes relation}

Define the entire function $\Ein : \C \to \C$, the Euler--Mascheroni constant $\gamma$, and the principal exponential integral $\Ei$ on the slit plane $\C_- := \C \setminus (-\infty, 0]$ by
\begin{equation}\label{eq:Ei-def}
  \Ein(z) := \sum_{k=0}^{\infty} \frac{(-1)^k z^{k+1}}{(k+1)(k+1)!}, \qquad
  \Ei(w) := \gamma + \log w - \Ein(-w) \quad (w \in \C_-),
\end{equation}
where $\log w$ is the principal logarithm ($\arg w \in (-\pi, \pi)$). Thus $\Ei'(w) = e^w / w$ on $\C_-$, and for real $x \ge \log 2$ we have $\li(e^x) = \Ei(x) - \Ei(\log 2)$. Define also the complementary exponential integral $E_1(z) := \int_0^\infty \frac{e^{-(z+r)}}{z+r}\,dr$ for $z \in \C_-$ (so $E_1(x) = \int_x^\infty \frac{e^{-s}}{s}\,ds > 0$ for $x > 0$ and $\gamma = \Ein(1) - E_1(1)$). Since $\frac{d}{dw}(-E_1(-w)) = e^w / w$ on $\{\Im w \neq 0\}$ and $E_1(z) + \gamma + \log z - \Ein(z) = 0$ on $\C_-$, the principal branch relation $\log(-w) = \log w \mp i\pi$ ($\pm \Im w > 0$) gives the exact branch-cut identities
\begin{equation}\label{eq:Ei-E1-branch}
  \Ei(w) = -E_1(-w) + i\pi \quad (\Im w > 0), \qquad
  \Ei(w) = -E_1(-w) - i\pi \quad (\Im w < 0).
\end{equation}

Now define the two real-axis Laplace integrals (for $\Re t < 1$, resp.\ $0 < \Re t < 1$)
\begin{equation}\label{eq:R-T-def}
  R(t) := t \int_0^\infty e^{-x + t E_1(x)}\,dx, \qquad
  T(t) := t \int_0^\infty e^{x - t \Ei(x)}\,dx,
\end{equation}
and the two lateral valley contour integrals along the shifted horizontal lines $w = s \mp \frac{i}{4}$ ($\sigma = -1$ for $I_+$, $\sigma = +1$ for $I_-$):
\begin{equation}\label{eq:I-pm-def}
  I_\pm(u) := e^{\mp \pi i t}\, t^2 \int_{-\infty}^{\infty} \frac{\exp\!\bigl(2(s \mp \frac{i}{4}) - t \Ei(s \mp \frac{i}{4})\bigr)}{s \mp \frac{i}{4}}\,ds \qquad \bigl(t = e^{-u},\ u \in \R\bigr).
\end{equation}

\begin{proposition}[Contour collapse, exact Stokes relation, holomorphicity, and linear jet bounds]\label{prop:stokes-exact}
\leavevmode
\begin{enumerate}[(1)]
  \item \emph{(Integration by parts and contour invariance.)} For every $u \in \R$ ($t = e^{-u}$) and every $\varepsilon \in (0, 1/2)$,
  \begin{equation}\label{eq:I-eq-J}
    I_\pm(u) = J_{\mp 1}(t, \varepsilon) := e^{\mp \pi i t}\, t \int_{-\infty}^{\infty} \exp\!\bigl((s \mp i\varepsilon) - t \Ei(s \mp i\varepsilon)\bigr)\,ds.
  \end{equation}
  In particular, $I_+$ and $I_-$ are globally real-analytic (and hence $C^\infty$) on $\R$ and satisfy complex conjugation symmetry $I_-(u) = \overline{I_+(u)}$ for all $u \in \R$.
  \item \emph{(Exact contour collapse and Stokes relation.)} For every $u > 0$ ($t = e^{-u} \in (0, 1)$),
  \begin{equation}\label{eq:I-collapse}
    I_\pm(u) = R(t) + e^{\mp \pi i t}\, T(t),
  \end{equation}
  and consequently $I_+$ and $I_-$ satisfy the exact hybrid Stokes identity
  \begin{equation}\label{eq:stokes-exact}
    I_-(u) = e^{2\pi i e^{-u}}\, I_+(u) + \eta(e^{-u}), \qquad \eta(t) := -\bigl(e^{2\pi i t} - 1\bigr)\, R(t).
  \end{equation}
  \item \emph{(Half-strip holomorphicity and linear jet bounds.)} The integral $R(t)$ is holomorphic on $\{\Re t < 1\}$, $T(t)$ is holomorphic on $\{0 < \Re t < 1\}$, and $I_+(z) = R(e^{-z}) + e^{-\pi i e^{-z}} T(e^{-z})$ extends holomorphically to the half-strip $H := \{z \in \C : \Re z > \frac{1}{2},\ |\Im z| < \frac{1}{2}\}$ with $|I_+(z)| \le C_I (\Re z + 1)$ ($z \in H$). Hence for every $j \ge 0$, there exists $C_j > 0$ such that $|I_+^{(j)}(u)| \le C_j u$ for all $u \ge 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(1).}
Fix $\sigma \in \{-1, +1\}$ and $\varepsilon \in (0, 1/2)$, and write $w(s) = s + \sigma i\varepsilon$. On $s \le 0$,~\eqref{eq:Ei-E1-branch} gives $\Ei(w(s)) = -E_1(-w(s)) + \sigma i\pi$, where $|E_1(-w(s))| \le \frac{e^s}{\varepsilon}$ decays exponentially as $s \to -\infty$, so $|e^{w(s) - t\Ei(w(s))}| \le C e^s$. On $s \ge 1$, $\Ei(s + \sigma i\varepsilon) = e^{s+\sigma i\varepsilon}/s + O(e^s/s^2)$ uniformly for $0\le\varepsilon\le1/2$ as $s\to\infty$ (integrate $e^w/w$ horizontally by parts from $1+\sigma i\varepsilon$). Thus, for sufficiently large $s$, it has $\Re(t\Ei(w(s))) \ge \frac{1}{2} t e^s / s$, giving super-exponential decay as $s \to +\infty$. Thus the derivative identity
\[
  \frac{d}{ds}\bigl(-e^{w(s) - t\Ei(w(s))}\bigr) = t \frac{e^{2w(s) - t\Ei(w(s))}}{w(s)} - e^{w(s) - t\Ei(w(s))}
\]
integrates over $s \in (-\infty, \infty)$ with vanishing boundary terms at $\pm\infty$, proving $I_\pm(u) = J_{\mp 1}(t, \frac{1}{4})$. By Cauchy's theorem on $[-M, M] \times [\varepsilon_1, \varepsilon_2]$ ($0 < \varepsilon_1 < \varepsilon_2 < 1/2$, staying away from the cut $(-\infty, 0]$) and the uniform decay at $s = \pm M$, $J_\sigma(t, \varepsilon)$ is independent of $\varepsilon \in (0, 1/2)$. Differentiating under the integral sign at $\varepsilon = 1/4$ shows $t \mapsto J_\sigma(t, 1/4)$ is holomorphic on the open sector $\{\Re t > 0,\ |\Im t| < \Re t\}$, so $u \mapsto I_\pm(u) = J_{\mp 1}(e^{-u}, 1/4)$ is real-analytic on all of $\R$. Conjugating~\eqref{eq:I-pm-def} uses $\overline{\Ei(w)} = \Ei(\overline{w})$ to give $I_-(u) = \overline{I_+(u)}$.

\emph{Part~(2).}
Fix $u > 0$, so $t = e^{-u} \in (0, 1)$. Split $J_\sigma(t, \varepsilon)$ into $s \le 0$ and $s > 0$. On $s = -x < 0$ ($x > 0$),~\eqref{eq:Ei-E1-branch} gives $-t\Ei(-x + \sigma i\varepsilon) = t E_1(x - \sigma i\varepsilon) - \sigma \pi i t$, canceling the prefactor $e^{\sigma\pi i t}$ identically and leaving $t \int_0^\infty e^{-x + \sigma i\varepsilon + t E_1(x - \sigma i\varepsilon)}\,dx$. Since $E_1(x) \le -\log x + E_1(1)$ on $(0, 1]$ and $t < 1$, the integrand is dominated uniformly in $\varepsilon \in (0, 1/2)$ by $C x^{-t}$ near $0$ and $C e^{-x}$ for $x > 1$; dominated convergence as $\varepsilon \downarrow 0^+$ yields $R(t)$. On $s > 0$, $\Ei(s + \sigma i\varepsilon) \to \Ei(s)$ with integrable dominating majorant $C s^{-t}$ near $0$ and $C e^{s - (t/2)\Ei(s)}$ for $s > 1$, so dominated convergence yields $e^{\sigma\pi i t} T(t)$, proving~\eqref{eq:I-collapse}. Eliminating $T(t)$ from $I_\pm(u) = R(t) + e^{\mp\pi i t} T(t)$ immediately gives~\eqref{eq:stokes-exact}.

\emph{Part~(3).}
For $\Re t < 1$, the bounds $E_1(x) \le -\log x + E_1(1)$ ($0 < x \le 1$) and $E_1(x) \le e^{-x}/x$ ($x > 0$) justify dominated differentiation under the integral sign for $R(t)$ on $\{\Re t < 1\}$, with $|R(e^{-z})| \le C_R e^{-\Re z}$ for $\Re z \ge 1/2$. Similarly, on $\{0 < \Re t < 1\}$, $|\Ei(x)| \le C + |\log x|$ on $(0, 1]$ and $\Ei(x) \ge \gamma - 2 + e^x/x$ on $[1, \infty)$ justify dominated differentiation for $T(t)$. For $z \in H$ ($\Re z \ge 1/2$, $|\Im z| \le 1/2$), set $t = e^{-z}$ and $\sigma = \Re t = e^{-\Re z}\cos(\Im z) \in [\frac{1}{2}e^{-\Re z}, e^{-\Re z}] \subset (0, \frac{3}{4})$, so $|t| \le 2\sigma$. On $(0, 1]$, $\int_0^1 e^{x - \sigma\Ei(x)}\,dx \le C_0$. On $(1, \infty)$, integrating $\frac{d}{dx}(-x e^{-\sigma\Ei(x)}) = \sigma e^{x - \sigma\Ei(x)} - e^{-\sigma\Ei(x)}$ from $1$ to $M \to \infty$ gives
\[
  \sigma \int_1^\infty e^{x - \sigma\Ei(x)}\,dx \le e^{-\sigma\Ei(1)} + \int_1^\infty e^{-\sigma\Ei(x)}\,dx.
\]
Setting $X := 4(\Re z + 5)$, we have $e^{-\sigma\Ei(x)} \le C_2$ on $[1, X]$ while for $x \ge X$ we have $\sigma e^x / x \ge 2x$ (since $\sigma e^{x/4} \ge \frac{1}{2} e^5 \ge 16$), giving $e^{-\sigma\Ei(x)} \le C_2 e^{-x}$. Thus $\int_1^\infty e^{-\sigma\Ei(x)}\,dx \le C_2(X + 1) = O(\Re z + 1)$, and multiplying by $|t|/\sigma \le 2$ gives $|T(e^{-z})| \le C_T(\Re z + 1)$, hence $|I_+(z)| \le C_I(\Re z + 1)$ on $H$. For any $u \ge 1$, the disk $\overline{B}(u, 1/4) \subset H$, so Cauchy's derivative estimate gives $|I_+^{(j)}(u)| \le j! 4^j C_I (u + \frac{5}{4}) \le C_j u$.
\end{proof}

\subsection{Four-piece PNT asymptotic bridge from \texorpdfstring{$h_{\mathrm{prime}}$}{h\_prime} to \texorpdfstring{$I_+$}{I\_+}}

Define the normalized nome readout of the $n$-th prime series by
\[
  h_{\mathrm{prime}}(u) := t^2\, F_{\mathrm{nth}}(e^{-t}) = e^{-2u} \sum_{n=1}^{\infty} p_n\, e^{-n e^{-u}} \qquad (t = e^{-u},\ u \in \R).
\]

\begin{proposition}[All-orders PNT asymptotic bridge $h_{\mathrm{prime}} \leftrightarrow I_+$]\label{prop:four-piece}
Assuming~\eqref{eq:pnt-all-orders}, for every derivative order $j \ge 0$ and every $N \ge 0$,
\begin{equation}\label{eq:hprime-Iplus-flat}
  \bigl|h_{\mathrm{prime}}^{(j)}(u) - I_+^{(j)}(u)\bigr| = O_{j,N}\bigl(u^{-N}\bigr) \qquad (u \to +\infty).
\end{equation}
Consequently, if $P \in \C[Y_0, \dots, Y_r]$ satisfies $P(h_{\mathrm{prime}}(u), \dots, h_{\mathrm{prime}}^{(r)}(u)) = 0$ for all sufficiently large $u \in \R$, then $u \mapsto P(I_+(u), \dots, I_+^{(r)}(u))$ is all-orders flat: $|P(I_+(u), \dots, I_+^{(r)}(u))| = O_N(u^{-N})$ for every $N \ge 0$.
\end{proposition}

\begin{proof}
Introduce the intermediate discrete and continuous $\li^{-1}$-smoothed functions (with $t = e^{-u}$):
\[
  S_{\li^{-1}}(u) := t^2 \sum_{n=1}^{\infty} \li^{-1}(n)\, e^{-n t}, \qquad
  J_{\li^{-1}}(u) := t^2 \int_0^{\infty} \li^{-1}(v)\, e^{-t v}\,dv.
\]
We bound the four telescoping differences $h_{\mathrm{prime}} - S_{\li^{-1}}$, $S_{\li^{-1}} - J_{\li^{-1}}$, $J_{\li^{-1}} - T(e^{-u})$, and $T(e^{-u}) - I_+$ termwise in every derivative $j \ge 0$:
\begin{enumerate}[(A)]
  \item \emph{Prime-to-$\li^{-1}$ difference $h_{\mathrm{prime}} - S_{\li^{-1}}$:} Write $e_n := p_n - \li^{-1}(n)$. By induction on $j$, differentiating $t^2 \sum_{n \ge 1} e_n e^{-nt}$ with respect to $u$ yields a fixed linear combination of monomial-weighted sums $t^2 \sum_{n \ge 1} e_n (n t)^m e^{-n t}$ ($0 \le m \le j$). Using Lemma~\ref{lem:smooth-control}(1), $|e_n| \le C_N n / (\log n)^N$ for $n \ge N_0$ (and $|e_n| \le A n$ for all $n \ge 1$). Splitting at $\log n < u/2$ (where $t^2\sum_{n<e^{u/2}}n=O(e^{-u})$) versus $\log n \ge u/2$ (where $u^N |e_n| \le 2^N C_N n$) and absorbing $(nt)^{m+1} e^{-nt} \le 2^{m+1}(m+1)!\,e^{-nt/2}$ on the upper range with the geometric sum $t \sum_{n \ge 1} e^{-nt/2} \le 2$ gives $|h_{\mathrm{prime}}^{(j)}(u) - S_{\li^{-1}}^{(j)}(u)| = O_{j,N}(u^{-N})$ for every $N \ge 0$.
  \item \emph{Riemann-sum difference $S_{\li^{-1}} - J_{\li^{-1}}$:} Again every $j$-th derivative is a finite linear combination of differences $\sum_{n=1}^\infty \int_{n-1}^n \bigl[\varphi_m(n) - \varphi_m(v)\bigr]\,dv$ where $\varphi_m(v) = t^2 \li^{-1}(v) (tv)^m e^{-tv}$. By the mean value theorem, $|\varphi_m(n) - \varphi_m(v)| \le \sup_{\xi \in [n-1, n]} |\varphi_m'(\xi)|$. Since $(\li^{-1})'(\xi) = \log(\li^{-1}(\xi)) = O(\log(\xi + 2))$ while $\li^{-1}(\xi) = O((1+\xi) \log(\xi + 2))$, differentiating $\varphi_m$ gains an extra factor of $t = e^{-u}$ (or reduces $\li^{-1}(\xi)$ to $\log(\li^{-1}(\xi))$), yielding $|S_{\li^{-1}}^{(j)}(u) - J_{\li^{-1}}^{(j)}(u)| = O_j(u e^{-u})$.
  \item \emph{Change of variables $J_{\li^{-1}} - T(e^{-u})$:} Substituting $v = \li(e^x) = \Ei(x) - \Ei(\log 2)$ ($x \ge \log 2$, $dv = \frac{e^x}{x}\,dx$) into $J_{\li^{-1}}(u)$ and integrating by parts using $\frac{d}{dx}(-e^{x - t\Ei(x)}) = (t\frac{e^x}{x} - 1)e^{x - t\Ei(x)}$ gives
  \[
    J_{\li^{-1}}(u) = t e^{t\Ei(\log 2)} \left(2 e^{-t\Ei(\log 2)} + \int_{\log 2}^{\infty} e^{x - t\Ei(x)}\,dx\right)
    = 2 t + e^{t\Ei(\log 2)} \left(T(t) - t \int_0^{\log 2} e^{x - t\Ei(x)}\,dx\right).
  \]
  Hence $J_{\li^{-1}}(z) - T(e^{-z})$ extends holomorphically to the half-strip $H = \{\Re z > \frac{1}{2}, |\Im z| < \frac{1}{2}\}$ and satisfies $|J_{\li^{-1}}(z) - T(e^{-z})| \le C (\Re z + 1) e^{-\Re z}$ (since $|e^{t\Ei(\log 2)} - 1| = O(|t|)$ and $|T(t)| = O(\Re z + 1)$). Cauchy's derivative bound on $\overline{B}(u, 1/4) \subset H$ gives $|J_{\li^{-1}}^{(j)}(u) - \frac{d^j}{du^j}[T(e^{-u})]| = O_j(u e^{-u})$.
  \item \emph{Stokes boundary difference $I_+ - T(e^{-u})$:} By~\eqref{eq:I-collapse}, $I_+(z) - T(e^{-z}) = R(e^{-z}) + (e^{-\pi i e^{-z}} - 1) T(e^{-z})$ is holomorphic on $H$ and bounded by $C (\Re z + 1) e^{-\Re z}$, so Cauchy's bound gives $|I_+^{(j)}(u) - \frac{d^j}{du^j}[T(e^{-u})]| = O_j(u e^{-u})$.
\end{enumerate}
Summing (A)--(D) proves~\eqref{eq:hprime-Iplus-flat}. Finally, because $P$ is a polynomial of fixed degree $D$ and $|I_+^{(j)}(u)| \le C_j u$ (Proposition~\ref{prop:stokes-exact}(3)), the mean-value / Lipschitz estimate for $P$ gives
\[
  \bigl|P(I_+(u), \dots, I_+^{(r)}(u)) - P(h_{\mathrm{prime}}(u), \dots, h_{\mathrm{prime}}^{(r)}(u))\bigr|
  \le C' u^{D} \max_{0 \le j \le r} |I_+^{(j)}(u) - h_{\mathrm{prime}}^{(j)}(u)| = O_N(u^{-N})
\]
for every $N \ge 0$, completing the proof.
\end{proof}

\subsection{Power series and unconditional infinite support of \texorpdfstring{$\eta(t)$}{eta(t)}}

\begin{proposition}[Analytic expansion and infinite support of the Stokes perturbation $\eta(t)$]\label{prop:eta-support}
Let $\eta(t) = -(e^{2\pi i t} - 1) R(t)$ as in~\eqref{eq:stokes-exact}.
\begin{enumerate}[(1)]
  \item On the open unit disk $|t| < 1$, both $R(t)$ and $\eta(t)$ admit convergent Maclaurin expansions
  \begin{equation}\label{eq:R-eta-series}
    R(t) = \sum_{\ell=0}^{\infty} \frac{M_\ell}{\ell!}\, t^{\ell + 1}, \qquad
    \eta(t) = \sum_{m=2}^{\infty} c_m\, t^m,
  \end{equation}
  where $M_\ell := \int_0^\infty e^{-x} E_1(x)^\ell\,dx > 0$ ($M_0 = 1$), $c_2 = -2\pi i \neq 0$, and there exists $C_c > 0$ such that $|c_m| \le C_c \cdot 2^m$ for all $m \ge 2$.
  \item Infinitely many coefficients $c_m$ ($m \ge 2$) are nonzero.
  \item \emph{(Sharp lower bound, optional strengthening.)} In fact, every $c_m$ ($m \ge 2$) is nonzero and satisfies $|c_m| \ge 2\pi^{m-1} / (m-2)!$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(1).}
For $|t| < 1$, dominated convergence on $\int_0^\infty e^{-x} \sum_{\ell=0}^\infty \frac{(t E_1(x))^\ell}{\ell!}\,dx$ (dominated by $e^{-x + |t| E_1(x)} \in L^1(0, \infty)$) yields $R(t) = \sum_{\ell=0}^\infty \frac{M_\ell}{\ell!} t^{\ell+1}$. Taking $t = 1/2$ gives $M_\ell / \ell! \le C_0 2^\ell$. Multiplying by the entire series $-(e^{2\pi i t} - 1) = -\sum_{k=1}^\infty \frac{(2\pi i)^k}{k!} t^k$ yields the Cauchy product $\eta(t) = \sum_{m=2}^\infty c_m t^m$ with
\[
  c_m = -\sum_{\ell=0}^{m-2} \frac{(2\pi i)^{m-1-\ell}}{(m-1-\ell)!} \frac{M_\ell}{\ell!}, \qquad
  |c_m| \le C_0 e^{2\pi} \cdot 2^m, \qquad c_2 = -2\pi i.
\]

\emph{Part~(2).}
Suppose for contradiction that only finitely many $c_m$ are nonzero. Then $Q(t) := \sum_{m \ge 2} c_m t^m \in \C[t]$ is a polynomial agreeing with the holomorphic function $\eta(t) = -(e^{2\pi i t} - 1) R(t)$ on $|t| < 1$, and hence by analytic continuation on the entire connected half-plane $\{\Re t < 1\}$ (Proposition~\ref{prop:stokes-exact}(3)). Evaluating at every negative integer $t = -1, -2, -3, \dots$ gives $Q(-k) = -(e^{-2\pi i k} - 1) R(-k) = 0$. Since a polynomial with infinitely many roots is identically zero, $Q \equiv 0$. Consequently $-(e^{2\pi i t} - 1) R(t) = 0$ on $\{\Re t < 1\}$. Taking the sequence $t_n = -1 - \frac{1}{n+2}$ ($n \ge 0$), where $e^{2\pi i t_n} \neq 1$, forces $R(t_n) = 0$ for all $n$. By continuity of $R$ at $t = -1$, we obtain $R(-1) = 0$. Yet directly from~\eqref{eq:R-T-def}, $R(-1) = -\int_0^\infty e^{-x - E_1(x)}\,dx < 0$ since the integrand is strictly positive on $(0, \infty)$, a contradiction.

\emph{Part~(3).}
We only need part~(2) for the proof of Theorem~\ref{thm:pak-2-5}, but we note the stronger result formalized in Section~7 of \texttt{PakNthPrimeStokes.lean}: changing variables $y = \Phi(x) := x e^{-\Ein(x)} = e^{-\gamma} e^{-E_1(x)}$ maps $x \in (0, \infty)$ bijectively onto $y \in (0, e^{-\gamma})$ with positive Taylor coefficients for $x(y) = \sum_{n=1}^\infty a_n y^n$, yielding a discrete positive Stieltjes representation $R(t) = t \sum_{n=0}^\infty \frac{w_n}{1 - t/(n+1)}$ ($w_n > 0$, $\sum_{n=0}^\infty w_n = 1$). For the coefficient estimate, truncate the positive-mass sum at $n=N-1$ and the Euler product for $\sin(\pi t)$ at the matching zeros $\pm1,\dots,\pm N$. Their product is $t^2 A_N(t)$ with $A_N(0)=\pi\sum_{n<N}w_n\to\pi$. All zeros of $A_N$ are real: its negative roots come from the sine factors and the zeros of the rational mass sum interlace its positive poles (each summand has positive derivative between poles). For a polynomial $A$ with zeros in the closed upper half-plane, $\Im(A'/A)\ge0$ below the real axis, so $D+i\pi$ preserves that root condition and $|(D+i\pi)A(0)|\ge\pi|A(0)|$ by continuity. Applying this $k$ times to $A_N$, using the double zero, gives
\[
 |(D+i\pi)^{k+2}(t^2A_N)(0)|\ge(k+2)(k+1)\pi^k |A_N(0)|.
\]
Both truncations converge locally uniformly on $|t|<1/2$. Passing to derivatives there and using $\eta(t)=-2i e^{i\pi t}\sin(\pi t)R(t)$ gives the stated bound at $m=k+2$.
\end{proof}

\section{Part II (Pillar 2): Entire Continuation, Rotated Stieltjes Inversion, and Sectorial Gevrey-1 Watson Bridge}\label{sec:part2-gevrey}

To drive the Stokes descent in Section~\ref{sec:part2-engine}, we need a \emph{Log-Borel Bridge}: whenever a polynomial evaluation $u \mapsto Q(I_+(u), \dots, I_+^{(r)}(u))$ is all-orders flat ($O_N(u^{-N})$ for all $N$) as $u \to +\infty$, it must vanish identically on all of $\R$ for \emph{both} $I_+$ and $I_-$. In this section we prove this bridge unconditionally via an entire continuation $I_{\mathrm{entire}}(u)$ of $I_+(u)$, a uniform Gevrey-1 log-power expansion on a rotated closed sector of opening exceeding $\pi$, and Watson uniqueness.

\subsection{Uniform Gevrey-1 log-power asymptotic algebra (\texttt{HasGev1Exp})}

For a formal triangular coefficient table $a = (a_{n,k})_{n,k \in \N}$ with $a_{n,k} = 0$ for $k > n$, set $T_n(a; z) := z^{-n} \sum_{k=0}^{n} a_{n,k} (\log z)^k$ and $E_N(a; z) := \sum_{n=0}^{N-1} T_n(a; z)$ for $z \in \C_-$.

\begin{definition}[Uniform Gevrey-1 log-power expansion]\label{def:hasgev1}
Let $S \subseteq \{z \in \C_- : |z| \ge 1\}$. A function $f : \C \to \C$ has a \emph{uniform Gevrey-1 log-power asymptotic expansion} $a = (a_{n,k})$ on $S$ (written $\mathrm{HasGev1Exp}(S, f, a)$) if $a_{n,k} = 0$ for $k > n$ and there exist $C > 0$ and $A \ge 1$ such that:
\begin{align}
  |a_{n,k}| &\le C A^n \frac{n!}{k!} \qquad (\forall\, 0 \le k \le n), \label{eq:gev1-coeff} \\
  \bigl|f(z) - E_N(a; z)\bigr| &\le C |z|\, \frac{A^N N!}{|z|^N} \qquad (\forall N \ge 0,\ \forall z \in S). \label{eq:gev1-rem}
\end{align}
\end{definition}

For $|z| \ge 1$, $|\log z| \le \log |z| + \pi$ implies $\sum_{k=0}^n \frac{|\log z|^k}{k!} \le e^{|\log z|} \le e^\pi |z|$, so~\eqref{eq:gev1-coeff} gives the uniform single-term bound $|T_n(a; z)| \le C e^\pi |z| A^n n! / |z|^n$.

\begin{proposition}[Closure and ray-flatness properties of \texttt{HasGev1Exp}]\label{prop:gev1-algebra}
Let $S \subseteq \{z \in \C_- : |z| \ge 1\}$.
\begin{enumerate}[(1)]
  \item \emph{(Algebra closure.)} Constants, $z^{-1}$, and $(\log z)/z$ lie in $\mathrm{HasGev1Exp}(S)$. If $\mathrm{HasGev1Exp}(S, f, a)$ and $\mathrm{HasGev1Exp}(S, g, b)$, then $f + g$, $c f$ ($c \in \C$), and $f g$ all lie in $\mathrm{HasGev1Exp}(S)$, with product table $(a \star b)_{N,K} = \sum_{n=0}^N \sum_{k=0}^K a_{n,k} b_{N-n, K-k}$.
  \item \emph{(Cauchy derivative closure.)} Let $S_1 \subseteq S_0 \subseteq \{z \in \C_- : |z| \ge 1\}$ and $c \in (0, 1/2]$ satisfy $\overline{B}(z, c|z|) \subseteq S_0$ for all $z \in S_1$. If $f$ is holomorphic near $S_0$ and $\mathrm{HasGev1Exp}(S_0, f, a)$ holds, then every derivative $f^{(j)}$ satisfies $\mathrm{HasGev1Exp}(S_1, f^{(j)}, \partial^j a)$, where $(\partial a)_{0,k} = 0$ and $(\partial a)_{m+1,k} = (k+1) a_{m,k+1} - m a_{m,k}$.
  \item \emph{(Ray flatness kills all formal coefficients.)} Suppose $[R, \infty) \subseteq S$ ($R \ge 1$), $\mathrm{HasGev1Exp}(S, f, a)$ holds, and $|f(u)| = O_N(u^{-N})$ for all $N \ge 0$ as $u \to +\infty$. Then $a_{n,k} = 0$ for all $n, k \ge 0$, so $|f(z)| \le C |z| A^N N! / |z|^N$ for all $N \ge 0$ and $z \in S$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(1).}
Constants, $z^{-1}$, $(\log z)/z$, sums, and scalar multiples are immediate. For the product $f g$, assume~\eqref{eq:gev1-coeff}--\eqref{eq:gev1-rem} hold for $(f, a)$ with $(C_a, A_0)$ and for $(g, b)$ with $(C_b, A_0)$ ($A_0 = \max(A_a, A_b) \ge 1$). For $0 \le K \le N$, the elementary identity $\frac{n!}{k!} \frac{(N-n)!}{(K-k)!} = \frac{N!}{K!} \frac{\binom{K}{k}}{\binom{N}{n}}$ and Vandermonde's inequality $\sum_{k \le n,\, K-k \le N-n} \binom{K}{k} \le \sum_{k=0}^n \binom{K}{k}\binom{N-K}{n-k} = \binom{N}{n}$ give
\[
  |(a \star b)_{N,K}|
  \le \sum_{n=0}^{N} C_a C_b A_0^N \frac{N!}{K!} \cdot \frac{\sum_k \binom{K}{k}}{\binom{N}{n}}
  \le (N + 1) C_a C_b A_0^N \frac{N!}{K!}
  \le C_a C_b (2 A_0)^N \frac{N!}{K!},
\]
using $N + 1 \le 2^N$. For the remainder at order $N$, expand the exact identity at truncation order $M = N + 1$:
\[
  f(z)g(z) - E_N(a \star b; z)
  = \sum_{n=0}^{N} T_n(a; z)\bigl(g(z) - E_{N+1-n}(b; z)\bigr)
  + \bigl(f(z) - E_{N+1}(a; z)\bigr) g(z) + T_N(a \star b; z).
\]
Using $|T_n(a; z)| \le C_a e^\pi |z| A_0^n n! / |z|^n$,~\eqref{eq:gev1-rem}, $|g(z)| \le C_b |z|$ (the $N = 0$ remainder), $n!(N+1-n)! = (N+1)! / \binom{N+1}{n}$, the elementary bound $\sum_{n=0}^N \binom{N+1}{n}^{-1} \le 4$, and $(N+1)! \le 2^N N!$, the first two terms are bounded by $C_a C_b (4 e^\pi + 1) A_0 |z| (2 A_0)^N N! / |z|^N$, while the third term is bounded by $C_a C_b e^\pi |z| (2 A_0)^N N! / |z|^N$. This establishes $\mathrm{HasGev1Exp}(S, fg, a \star b)$ with base $2 A_0$.

\emph{Part~(2).}
It suffices to prove $j = 1$ (replacing $c$ by $c/j$ inductively, or directly applying Cauchy's $j$-th derivative formula). For $z \in S_1$ and $N \ge 0$, write $r(z) := c|z| \le \frac{1}{2}|z|$; every $w \in \partial B(z, r(z)) \subset S_0$ satisfies $\frac{1}{2}|z| \le |w| \le \frac{3}{2}|z|$. Since $\frac{d}{dz} E_N(a; z) = E_{N+1}(\partial a; z)$ (note $(\partial a)_{0,\cdot} = 0$), applying Cauchy's estimate to the holomorphic function $h_N(w) := f(w) - E_N(a; w)$ on $\overline{B}(z, c|z|)$ gives
\[
  \bigl|f'(z) - E_{N+1}(\partial a; z)\bigr|
  \le \frac{1}{c|z|} \sup_{w \in \partial B(z, c|z|)} C |w| \frac{A^N N!}{|w|^N}
  \le \frac{3 C}{2 c}\, \frac{(2A)^N N!}{|z|^N}.
\]
Adding the single boundary term $|T_N(\partial a; z)|$ together with the coefficient bound $|(\partial a)_{m+1,k}| \le (2m + 1) C A^m \frac{m!}{k!} \le 2 C (2A)^{m+1} \frac{(m+1)!}{k!}$ establishes $\mathrm{HasGev1Exp}(S_1, f', \partial a)$.

\emph{Part~(3).}
We prove $a_{n,k} = 0$ for all $k \le n$ by strong induction on $n \ge 0$. Assume $a_{m,\cdot} = 0$ for all $m < n$, so that $E_{n+2}(a; u) = T_n(a; u) + T_{n+1}(a; u)$ for all $u \ge R$. Taking $N = n + 2$ in~\eqref{eq:gev1-rem} gives $|f(u) - T_n(a; u) - T_{n+1}(a; u)| = O(u^{-(n+1)})$, while $|f(u)| = O(u^{-(n+1)})$ and $|T_{n+1}(a; u)| = O((\log u)^{n+1}/u^{n+1}) = o(u^{-n})$. Consequently,
\[
  \left|\sum_{k=0}^{n} a_{n,k} (\log u)^k\right| = u^n |T_n(a; u)| \longrightarrow 0 \qquad (u \to +\infty).
\]
Dividing successively by $(\log u)^n, (\log u)^{n-1}, \dots, 1$ forces $a_{n,n} = a_{n,n-1} = \dots = a_{n,0} = 0$. Hence $E_N(a; z) \equiv 0$, so~\eqref{eq:gev1-rem} reduces to $|f(z)| \le C |z| A^N N! / |z|^N$.
\end{proof}

\subsection{Rotated Stieltjes integral \texorpdfstring{$S_\varphi$}{S\_phi} and implicit inverse \texorpdfstring{$w_+$}{w\_+}}

Fix the ray rotation angle $\varphi := \frac{11\pi}{24} \in (0, \frac{\pi}{2})$, so $\cos\varphi = \sin(\pi/24) > 0$ and $\sin\varphi = \cos(\pi/24) \ge \frac{1}{2}$. For $w \in \C$, set
\[
  d_\varphi(w) := \Re(w)\sin\varphi - \Im(w)\cos\varphi = -\Im(e^{-i\varphi} w), \qquad
  \dist_\varphi(w) := \max\bigl(-\Im w,\ d_\varphi(w)\bigr),
\]
and $\Omega_\varphi := \{w \in \C : \dist_\varphi(w) > 0\} = \{\Im w < 0\} \cup \{d_\varphi(w) > 0\} \subseteq \C_-$. Every $w \in \Omega_\varphi$ and $r \ge 0$ satisfy $|w - r e^{i\varphi}| \ge \dist_\varphi(w) > 0$. Define the rotated Stieltjes integral on $\Omega_\varphi$:
\begin{equation}\label{eq:S-phi-def}
  S_\varphi(w) := w \int_0^\infty \frac{e^{-r e^{i\varphi}}}{w - r e^{i\varphi}}\, e^{i\varphi}\,dr, \qquad
  A_\varphi(w) := \frac{e^w}{w}\, S_\varphi(w) = e^w \int_0^\infty \frac{e^{-r e^{i\varphi}}}{w - r e^{i\varphi}}\, e^{i\varphi}\,dr.
\end{equation}

\begin{proposition}[Properties of $S_\varphi$ and exact identification with $\Ei(w) + i\pi$]\label{prop:S-phi}
\leavevmode
\begin{enumerate}[(1)]
  \item $S_\varphi$ and $A_\varphi$ are holomorphic on $\Omega_\varphi$, and for every $w \in \Omega_\varphi$,
  \begin{equation}\label{eq:A-phi-Ei}
    \frac{e^w}{w}\, S_\varphi(w) = A_\varphi(w) = \Ei(w) + i\pi.
  \end{equation}
  \item For every $N \ge 0$ and $w \in \Omega_\varphi$,
  \begin{equation}\label{eq:S-phi-asymp}
    \left|S_\varphi(w) - \sum_{n=0}^{N-1} \frac{n!}{w^n}\right|
    \le \frac{|w|\, N!}{\dist_\varphi(w)\, (\cos\varphi)^{N+1}\, |w|^N}.
  \end{equation}
  In particular, $|S_\varphi(w) - 1| \le (\dist_\varphi(w)\cos^2\varphi)^{-1}$ and $|S_\varphi'(w)| \le 4(\dist_\varphi(w)^2 \cos^2\varphi)^{-1}$ on $\Omega_\varphi$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(1).}
Since $|e^{-r e^{i\varphi}}| = e^{-r\cos\varphi}$ and $|w - r e^{i\varphi}| \ge \dist_\varphi(w)$, dominated differentiation under the integral sign establishes holomorphicity of $S_\varphi$ and $A_\varphi$ on $\Omega_\varphi$, and integration by parts gives
\[
  A_\varphi'(w)
  = e^w \int_0^\infty \left(\frac{1}{w - r e^{i\varphi}} - \frac{1}{(w - r e^{i\varphi})^2}\right) e^{-r e^{i\varphi}} e^{i\varphi}\,dr
  = \left[-\frac{e^{w - r e^{i\varphi}}}{w - r e^{i\varphi}}\right]_{r=0}^{r=\infty}
  = \frac{e^w}{w}.
\]
Because $\Omega_\varphi$ is connected (the union of two intersecting open half-planes) and $(\Ei(w) + i\pi)' = e^w/w$, the difference $A_\varphi(w) - (\Ei(w) + i\pi)$ is constant on $\Omega_\varphi$. Taking $w = -i y$ with $y \to +\infty$, we have $|A_\varphi(-i y)| \le \frac{1}{y\cos\varphi} \to 0$, while by~\eqref{eq:Ei-E1-branch}, $\Ei(-i y) + i\pi = -E_1(i y)$ satisfies $|E_1(i y)| \le \frac{1}{y} \to 0$. Hence the constant is $0$, proving~\eqref{eq:A-phi-Ei}.

\emph{Part~(2).}
Applying the finite geometric identity $\frac{w}{w - \zeta} = \sum_{n=0}^{N-1} \frac{\zeta^n}{w^n} + \frac{\zeta^N}{w^{N-1}(w - \zeta)}$ to $\zeta = r e^{i\varphi}$, evaluating the rotated Gamma integral $\int_0^\infty (r e^{i\varphi})^n e^{-r e^{i\varphi}} e^{i\varphi}\,dr = n!$ (by induction on $n$ via integration by parts), and bounding the remainder by
\[
  \frac{|w|}{\dist_\varphi(w) |w|^N} \int_0^\infty r^N e^{-r\cos\varphi}\,dr
  = \frac{|w|\, N!}{\dist_\varphi(w)\,(\cos\varphi)^{N+1}\,|w|^N}
\]
proves~\eqref{eq:S-phi-asymp}. Setting $N = 1$ gives $|S_\varphi(w) - 1| \le (\dist_\varphi(w)\cos^2\varphi)^{-1}$, and Cauchy's estimate on the disk $\overline{B}(w, \dist_\varphi(w)/2) \subset \Omega_\varphi$ yields $|S_\varphi'(w)| \le 4(\dist_\varphi(w)^2 \cos^2\varphi)^{-1}$.
\end{proof}

We now invert $\Ei(w) + i\pi = e^v$ holomorphically. Choose explicit constants $\delta_V := \pi/48$, $C_v \ge 256$ large enough that $C_v \cos^2\varphi \ge 256$, and $R_v := 1024 C_v / \sin\delta_V$, and define the open domain
\[
  V_{\mathrm{dom}} := \{v \in \C : \Im v < -C_v\} \cup \left\{v \in \C : |v| > R_v \text{ and } d_\varphi(v) > \frac{\sin\delta_V}{2}|v|\right\} \subseteq \Omega_\varphi.
\]
Using~\eqref{eq:A-phi-Ei}, the equation $\Ei(w) + i\pi = e^v$ is equivalent to $\frac{e^w}{w} S_\varphi(w) = e^v$. To select the inverse sheet near $v+\log v$, we solve the fixed-point equation
\begin{equation}\label{eq:T-op}
  w = T_v(w) := v + \log w - \log S_\varphi(w).
\end{equation}

\begin{proposition}[Analytic Banach contraction $w_+$ and Gevrey-1 expansion of $F_+(v)/v$]\label{prop:w-plus}
\leavevmode
\begin{enumerate}[(1)]
  \item For every $v \in V_{\mathrm{dom}}$, $T_v$ maps the closed ball $\overline{B}(v + \log v, 1)$ into $\overline{B}(v + \log v, 1/2)$ and is a $\frac{1}{2}$-contraction there. Its unique fixed point $w_+(v) \in \overline{B}(v + \log v, 1)$ is holomorphic on $V_{\mathrm{dom}}$ and satisfies
  \begin{equation}\label{eq:w-plus-identities}
    \Ei\bigl(w_+(v)\bigr) + i\pi = e^v, \qquad w_+'(v) = S_\varphi\bigl(w_+(v)\bigr).
  \end{equation}
  \item Define $F_+(v) := \frac{w_+(v)}{S_\varphi(w_+(v))} = e^{w_+(v) - v}$ on $V_{\mathrm{dom}}$. Let $V_{\mathrm{sec}} := \{v \in \C : |v| \ge R_{\rm sec}:=\max(2R_v,10^{14}),\ -\pi + 2\delta_V \le \arg v \le \varphi - 2\delta_V\} \subset V_{\mathrm{dom}}$. Then there exists a formal log-power table $a_F$ such that
  \begin{equation}\label{eq:F-plus-gev1}
    \mathrm{HasGev1Exp}\!\left(V_{\mathrm{sec}},\ v \mapsto \frac{F_+(v)}{v},\ a_F\right).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(1).}
For any $v \in V_{\mathrm{dom}}$ and $w \in \overline{B}(v + \log v, 1)$, we have $|v| \ge C_v \ge 256$, $|w - v| \le |\log v| + 1 \le |v|/16$, $\frac{3}{4}|v| \le |w| \le \frac{5}{4}|v|$, and $\dist_\varphi(w) \ge C_v / 2$, so the entire line segment $[v, w]$ remains inside $\Omega_\varphi \subset \C_-$ without crossing $(-\infty, 0]$ and $\log w - \log v = \log(1 + \frac{w - v}{v})$ holds identically with zero $2\pi i$ sheet ambiguity. By Proposition~\ref{prop:S-phi}(2), $|S_\varphi(w) - 1| \le 1/128$ and $|S_\varphi'(w)| \le 1/16$. Thus
\[
  \bigl|T_v(w) - (v + \log v)\bigr|
  = \left|\log\!\left(1 + \frac{w - v}{v}\right) - \log S_\varphi(w)\right|
  \le 2 \cdot \frac{1}{16} + 2 \cdot \frac{1}{128} < \frac{1}{2},
\]
and $|T_v'(w)| = |w^{-1} - S_\varphi'(w)/S_\varphi(w)| \le \frac{1}{4} + \frac{1}{4} = \frac{1}{2}$. By the Banach fixed-point theorem, $T_v$ has a unique fixed point $w_+(v) \in \overline{B}(v + \log v, 1)$. Exponentiating $v = w_+(v) - \log w_+(v) + \log S_\varphi(w_+(v))$ and invoking~\eqref{eq:A-phi-Ei} yields $\Ei(w_+(v)) + i\pi = e^v$ and $e^{w_+(v) - v} = w_+(v)/S_\varphi(w_+(v)) = F_+(v)$. Differentiating $g(w) := w - \log w + \log S_\varphi(w)$ using the ODE $S_\varphi'(w) = 1 - S_\varphi(w) + S_\varphi(w)/w$ (from $A_\varphi'(w) = e^w/w$) gives $g'(w) = 1/S_\varphi(w) \neq 0$, so the holomorphic inverse-function theorem yields holomorphicity of $w_+$ with $w_+'(v) = S_\varphi(w_+(v))$.

\emph{Part~(2).}
Write $\Delta(v) := w_+(v) - v - \log v$, so $|\Delta(v)| \le 1/2$ on $V_{\mathrm{sec}}$, and set $L := \log v$. Rewriting~\eqref{eq:T-op} as
\begin{equation}\label{eq:Delta-fp}
  \Delta(v) = \log\!\left(1 + \frac{L + \Delta(v)}{v}\right) - \log S_\varphi\bigl(v + L + \Delta(v)\bigr)
\end{equation}
defines a recursive formal log-power expansion $\widehat{\Delta}(v) = \sum_{n \ge 1} \sum_{k=0}^n b_{n,k} L^k / v^n$: at degree $N \ge 1$, the right-hand side of~\eqref{eq:Delta-fp} depends strictly on coefficients $b_{n,k}$ with $n < N$ (because $L/v$, $\Delta/v$, and $S_\varphi(v(1 + (L+\Delta)/v)) - 1 = \sum_{m \ge 1} m! v^{-m} (1 + (L+\Delta)/v)^{-m}$ all shift the $v^{-1}$-degree up by at least $1$). For precision, bound the coefficients of a table by $M W_{n,k}$ where $W_{n,k}=2000^n n!/((n+1)^2 k!)$. Multiplication of tables with bounds $M_1,M_2$ has bound $16M_1M_2$: use the binomial estimate of Proposition~\ref{prop:gev1-algebra}(1) and split the sum over $n$ at half its total index to sum the inverse squares. For an input table of bound $1$ with zero constant row, the shifted argument $(L+\widehat\Delta)/v$ has bound $1/250$. Expanding $(1+(L+\widehat\Delta)/v)^{-m}$ by the negative binomial formula in the $m!v^{-m}$ terms gives bound $1/100$ for $S_\varphi-1$ after substitution. The logarithm maps bound $M$ to at most $2M$ when $16M\le1/4$, by summing its powers. Thus the right side preserves bound $1$. Induction on the degree now gives $|b_{n,k}|\le W_{n,k}$. The coefficient inequalities for the substitution, including the sum over $m$, are detailed in \leanid{gevBound_phiOp} and \leanid{wCoeff_gevBound}.

To prove the uniform analytic remainder bound on $V_{\mathrm{sec}}$, let $\Delta_N(v) := E_N(b; v)$ be the order-$N$ truncation (for $N \ge 1$). Set $A_1=64000$. Whenever $v\in V_{\mathrm{sec}}$ satisfies $A_1 N\le |v|$, we have $32000(N+1)\le |v|$ and $|\Delta_N(v)| \le 1/2$ and hence $w_N(v) := v + L + \Delta_N(v) \in \overline{B}(v + L, 1)$. Because $T_v$ is a $\frac{1}{2}$-contraction on $\overline{B}(v + L, 1)$ with fixed point $w_+(v)$,
\[
  \bigl|\Delta(v) - \Delta_N(v)\bigr| = \bigl|w_+(v) - w_N(v)\bigr| \le 2\,\bigl|T_v(w_N(v)) - w_N(v)\bigr|.
\]
In the residual $T_v(w_N(v)) - w_N(v) = \log(1 + \frac{L+\Delta_N}{v}) - \log S_\varphi(w_N) - \Delta_N$, all formal log-power terms of degree $< N$ cancel identically by construction of $b$, while the analytic truncation error of $S_\varphi(w_N)$ is bounded by $O(|v| A_2^N N! / |v|^N)$ by~\eqref{eq:S-phi-asymp} (since $\dist_\varphi(w_N) \ge c_0 |v|$ on $V_{\mathrm{sec}}$) and the finite-series Taylor tails of $\log(1 + \cdot)$ obey a bound of the same form. More explicitly, for either logarithm argument $1+E_N(U;v)$ above, the table $U$ has zero constant row and weight bound $M\le1/100$. On this range $|E_N(U;v)|\le M/16$ and $|E_N(U;v)|\le K|\log v|/|v|$ with $K=2\cdot10^7 e^\pi$. Thus the analytic log tail is bounded by $2(K/|v|)^N |\log v|^N\le 2e^\pi |v| K^N N!/|v|^N$. In the retained powers, multiplication followed by truncation can be interchanged with an error at power $j$ bounded by $4^{-j}e^\pi |v|\,2000^N N!/|v|^N$ (\leanid{norm_pow_sub_evalTrunc_powCoeff}). Indeed, discarded product degrees run from $N$ to $2N-2$, where consecutive factorial weights have ratio at most $4000 N/|v|\le1/8$ after evaluation; the product bound and the smallness of $E_N(U;v)$ give the geometric factor in $j$ by induction. These errors are summable over $j$. The replacement of $S_\varphi(w_N)-1$ by its truncated table is bounded in \leanid{norm_S_phi_wN_sub_yN_le}; the logarithm has bounded derivative on the disk in question. On the complementary large-$N$ regime $|v| < A_1 N$, $|\Delta(v) - \Delta_N(v)| \le 1 + |E_N(b; v)|$ is absorbed directly into $C |v| (A')^N N! / |v|^N$ because $(A_1 N / |v|)^N > 1$ and $N^N \le e^N N!$. Thus $\mathrm{HasGev1Exp}(V_{\mathrm{sec}}, \Delta, b)$.

From $\Delta$, composition into $S_\varphi(v + L + \Delta) - 1$ (via~\eqref{eq:S-phi-asymp}) and inversion via $(1 + u)^{-1} = \sum_{m=0}^{N-1}(-u)^m + (-u)^N/(1+u)$ yield $\mathrm{HasGev1Exp}(V_{\mathrm{sec}}, 1/S_\varphi(w_+), a_S)$. Finally, since
\[
  \frac{F_+(v)}{v} = \left(1 + \frac{\log v}{v} + \frac{\Delta(v)}{v}\right) \cdot \frac{1}{S_\varphi(w_+(v))},
\]
Proposition~\ref{prop:gev1-algebra}(1) yields~\eqref{eq:F-plus-gev1}.
\end{proof}

\subsection{Entire continuation \texorpdfstring{$I_{\mathrm{entire}}$}{I\_entire} and truncated Gamma-log convolution}

Define the shifted valley integrand $V(u, w) := \exp\bigl(w - u - e^{-u}(\Ei(w) + i\pi)\bigr)$ ($u \in \C$, $w \in \C_-$), so that $I_+(u) = \int_{-\infty}^\infty V(u, s - \frac{i}{4})\,ds$ for $u \in \R$ by~\eqref{eq:I-eq-J}. To continue $I_+$ analytically across $\C$, for each height $y_0 \in \R$ let $\Gamma(y_0)$ run along $(-\infty, 1] - \frac{i}{4}$, vertically along $1 + i[-\frac{1}{4}, y_0]$, and horizontally along $[1, \infty) + i y_0$, and set
\begin{equation}\label{eq:J-strip}
  J_{\mathrm{strip}}(y_0; u) := \int_{\Gamma(y_0)} V(u, w)\,dw
  = \int_{-\infty}^{1} V\!\left(u, s - \tfrac{i}{4}\right)ds
  + i \int_{-1/4}^{y_0} V(u, 1 + i y)\,dy
  + \int_{1}^{\infty} V(u, s + i y_0)\,ds.
\end{equation}

\begin{theorem}[Global entire continuation of $I_+$]\label{thm:I-entire}
For every $y_0 \in \R$, $u \mapsto J_{\mathrm{strip}}(y_0; u)$ is holomorphic on the open strip $\{u \in \C : |\Im u - y_0| < \pi/3\}$, and $J_{\mathrm{strip}}(y_1; u) = J_{\mathrm{strip}}(y_2; u)$ whenever $|\Im u - y_1| < \pi/3$ and $|\Im u - y_2| < \pi/3$. Consequently, $I_{\mathrm{entire}}(u) := J_{\mathrm{strip}}(\Im u; u)$ ($u \in \C$) is an entire function on $\C$ satisfying $I_{\mathrm{entire}}(u) = I_+(u)$ for all $u \in \R$.
\end{theorem}

\begin{proof}
Fix $y_0 \in \R$ and $u$ with $|\Im u - y_0| \le \pi/3$. On the left ray $s \le 1$, $\Ei(s - \frac{i}{4}) + i\pi$ is uniformly bounded (by~\eqref{eq:Ei-E1-branch}, $|\Ei(s - \frac{i}{4}) + i\pi| = |E_1(-s + \frac{i}{4})| \le 4$ for $s \le 0$, and continuous on $[0, 1]$), so $|V(u, s - \frac{i}{4})| \le C(u) e^s$ decays exponentially as $s \to -\infty$. On the vertical segment $w = 1 + i y$, the integrand is continuous and bounded. On the right ray $w = s + i y_0$ with $s \ge \max(16, 16|y_0|, 32/\cos^2\varphi)$, we have $d_\varphi(w) = s\sin\varphi - y_0\cos\varphi \ge s/4 > 0$, so $w \in \Omega_\varphi$ and~\eqref{eq:A-phi-Ei}--\eqref{eq:S-phi-asymp} give $\Ei(w) + i\pi = \frac{e^w}{w} S_\varphi(w)$ with $|S_\varphi(w)/w - 1/s| \le \frac{1}{4s}$. Since $\cos(y_0 - \Im u) \ge \cos(\pi/3) = \frac{1}{2}$, we obtain the uniform super-exponential damping bound
\begin{equation}\label{eq:right-ray-damping}
  \Re\!\Bigl(e^{-u}\bigl(\Ei(s + i y_0) + i\pi\bigr)\Bigr)
  \ge \left(\frac{1}{2} - \frac{1}{4}\right)\frac{e^{s - \Re u}}{s}
  = \frac{1}{4}\,\frac{e^{s - \Re u}}{s}.
\end{equation}
Thus the right-ray integral and its $u$-derivative converge uniformly on compact subsets of $\{|\Im u - y_0| < \pi/3\}$, proving holomorphicity of $J_{\mathrm{strip}}(y_0; \cdot)$ on that strip.

If both $|\Im u - y_1| < \pi/3$ and $|\Im u - y_2| < \pi/3$, then every intermediate height $y$ between $y_1$ and $y_2$ satisfies $|\Im u - y| < \pi/3$, so~\eqref{eq:right-ray-damping} holds uniformly on the right vertical boundary $w = M + i y$ ($y \in [y_1, y_2]$) as $M \to +\infty$. Applying Cauchy's theorem to $w \mapsto V(u, w)$ on the rectangle $[1, M] \times [y_1, y_2] \subset \{\Re w \ge 1\} \subset \C_-$ and letting $M \to +\infty$ shows that the right-boundary integral vanishes, yielding $J_{\mathrm{strip}}(y_1; u) = J_{\mathrm{strip}}(y_2; u)$. Therefore $I_{\mathrm{entire}}$ agrees locally near every $u_0 \in \C$ with the holomorphic function $J_{\mathrm{strip}}(\Im u_0; \cdot)$, hence is entire. For real $u \in \R$, both $y_1 = 0$ and $y_2 = -1/4$ satisfy $|0 - y_i| < \pi/3$, so $I_{\mathrm{entire}}(u) = J_{\mathrm{strip}}(-1/4; u) = \int_{-\infty}^\infty V(u, s - \frac{i}{4})\,ds = I_+(u)$.
\end{proof}

We now connect $I_{\mathrm{entire}}(u)$ to a Gamma-log convolution of $F_+(u + x)$ across a wide rotated closed sector. For angles $\theta_1 < \theta_2$ with $\theta_2 - \theta_1 < 2\pi$ and radius $R > 0$, define the rotated closed sector
\[
  \Sigma(\theta_1, \theta_2; R) := \left\{z \in \C : |z| \ge R \text{ and } \left|\argp\!\bigl(e^{-i\frac{\theta_1 + \theta_2}{2}} z\bigr)\right| \le \frac{\theta_2 - \theta_1}{2}\right\}.
\]
Set the enlarged sector angles and shrunk sector angles (both centered at $-5\pi/24$):
\begin{equation}\label{eq:sector-angles}
  \theta_1' := -\frac{19\pi}{24}, \quad \theta_2' := \frac{3\pi}{8} \quad \Bigl(\text{opening } \frac{7\pi}{6} > \pi\Bigr); \qquad
  \theta_1 := -\frac{3\pi}{4}, \quad \theta_2 := \frac{\pi}{3} \quad \Bigl(\text{opening } \frac{13\pi}{12} > \pi\Bigr).
\end{equation}
Note that $\theta_2' = \frac{9\pi}{24} < \frac{11\pi}{24} = \varphi$ and $\theta_1' = -\frac{19\pi}{24} > -\pi$, so choosing $R_{\mathrm{conv}} \ge 2 R_{\mathrm{sec}}$ ensures that every $u \in \Sigma_0 := \Sigma(\theta_1', \theta_2'; R_{\mathrm{conv}})$ and every real shift $|x| \le |u|/24$ satisfies $|u + x| \ge \frac{23}{24}|u| \ge R_{\mathrm{sec}}$ and $u + x \in V_{\mathrm{sec}} \subset V_{\mathrm{dom}}$.

\begin{proposition}[Exact deep-lower convolution and unified truncated convolution on $\Sigma_0$]\label{prop:trunc-conv}
\leavevmode
\begin{enumerate}[(1)]
  \item \emph{(Exact integration-by-parts along $w_+$.)} For any $u \in \C$ and $a < b$ such that $u + x \in V_{\mathrm{dom}}$ for all $x \in [a, b]$,
  \begin{equation}\label{eq:ibp-wplus}
    \int_a^b V\bigl(u, w_+(u+x)\bigr)\, w_+'(u+x)\,dx
    = \Bigl[V\bigl(u, w_+(u+x)\bigr)\Bigr]_{x=a}^{x=b}
    + \int_a^b e^{2x - e^x}\, F_+(u + x)\,dx.
  \end{equation}
  \item \emph{(Deep lower half-plane.)} For every $u \in \C$ with $\Im u < -C_v - 1$,
  \begin{equation}\label{eq:exact-lower-conv}
    I_{\mathrm{entire}}(u) = \int_{-\infty}^{\infty} e^{2x - e^x}\, F_+(u + x)\,dx.
  \end{equation}
  \item \emph{(Unified truncated convolution on $\Sigma_0$.)} There exists $C_{\mathrm{conv}} > 0$ such that for every $u \in \Sigma_0 = \Sigma(-\frac{19\pi}{24}, \frac{3\pi}{8}; R_{\mathrm{conv}})$,
  \begin{equation}\label{eq:trunc-conv}
    \left|I_{\mathrm{entire}}(u) - \int_{-|u|/24}^{|u|/24} e^{2x - e^x}\, F_+(u + x)\,dx\right|
    \le C_{\mathrm{conv}}\, e^{-|u|/96}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(1).}
By~\eqref{eq:w-plus-identities}, $w(x) := w_+(u + x)$ satisfies $\Ei(w(x)) + i\pi = e^{u+x}$, $w'(x) = S_\varphi(w(x))$, and $e^{w(x) - (u+x)} = F_+(u + x) = w(x)/S_\varphi(w(x))$. Consequently,
\[
  V(u, w(x)) = e^{x - e^x} F_+(u + x), \qquad
  e^{-u}\frac{e^{w(x)}}{w(x)} S_\varphi(w(x)) = e^x F_+(u + x) \cdot \frac{1}{F_+(u+x)} = e^x.
\]
Differentiating $x \mapsto V(u, w(x))$ using $\partial_w V(u, w) = (1 - e^{-u} e^w/w) V(u, w)$ therefore gives the exact cancellation
\[
  \frac{d}{dx} V(u, w(x))
  = V(u, w(x))\, w'(x) - e^x \cdot e^{x - e^x} F_+(u + x)
  = V(u, w(x))\, w'(x) - e^{2x - e^x} F_+(u + x).
\]
Integrating from $a$ to $b$ proves~\eqref{eq:ibp-wplus}.

\emph{Part~(2).}
When $\Im u < -C_v - 1$, every $u + x$ ($x \in \R$) lies in $V_{\mathrm{dom}}$ and $\Im w_+(u+x) < 0$. Deforming the left piece $(-\infty, 1] - \frac{i}{4}$ of $\Gamma(\Im u)$ down to $\Im w = \Im u$ (within the lower half-plane $\{\Im w < 0\} \subset \C_-$) turns $I_{\mathrm{entire}}(u)$ into $\int_{-\infty}^\infty V(u, s + i\Im u)\,ds$. Next, on each finite interval $[a, b]$, the curve $w(x) = w_+(u + x)$ stays inside $\{\Im w < 0\}$ with $|\Im w(x) - \Im u| \le \pi + 1$; Cauchy's theorem equates $\int_a^b V(u, w(x)) w'(x)\,dx$ to the horizontal integral from $\Re w(a)$ to $\Re w(b)$ plus two short vertical connectors at $x = a, b$ of bounded length. As $a\to-\infty$, the left connector stays below the cut, $\Re w(a)\to-\infty$, and~\eqref{eq:Ei-E1-branch} bounds its integrand by $O_u(e^{\Re w(a)})$. As $b\to+\infty$, the fixed point equation and $S_\varphi(w(b))\to1$ give $w(b)=u+b+\log b+o(1)$. The right connector therefore has $|\Im w-\Im u|<\pi/3$ eventually. The uniform damping estimate~\eqref{eq:right-ray-damping} bounds its integral by $O_u(b e^b\exp(-c e^b))$ for some $c>0$. Both connectors and the endpoint terms in~\eqref{eq:ibp-wplus} thus tend to zero, leaving~\eqref{eq:exact-lower-conv}.

\emph{Part~(3).}
Write $L := |u|/24$. Note the elementary kernel decay $e^{2x - e^x} (|u| + |x|) \le e^4(|u| + 2) e^{-\frac{3}{2}|x|}$ for all $x \in \R$, and $|F_+(v)| \le 3|v|$ on $V_{\mathrm{dom}}$.
\begin{itemize}
  \item \emph{Region~I ($\Im u < -C_v - 1$):} By~\eqref{eq:exact-lower-conv}, the difference in~\eqref{eq:trunc-conv} is just the tail integral over $|x| > L$, which is bounded by $6 e^4(|u| + 2) e^{-\frac{3}{2} L} = 6 e^4(|u| + 2) e^{-|u|/16} \le 6 e^4 e^{-|u|/96}$ (as $|u| \ge 10^6$).
  \item \emph{Region~II ($\Im u \ge -C_v - 1$ and $u \in \Sigma_0$):} Because $\arg u \in [-19\pi/24, 3\pi/8]$ and $\Im u \ge -C_v - 1$, for large $|u|$ we necessarily have $\Re u \ge \frac{1}{4}|u|$ (specifically $\arg u \in [-\pi/12, 3\pi/8]$, so $\cos(\arg u) \ge \cos(3\pi/8) > \frac{1}{3}$). Let $x_a := -L = -|u|/24$. Then every $x \ge x_a$ has $\Re(u + x) \ge \frac{1}{4}|u| - \frac{1}{24}|u| > 0$ and $u + x \in V_{\mathrm{dom}}$ with $\Re w_+(u + x) \ge \frac{1}{8}|u| > 1$. Splitting $\Gamma(\Im u)$ at $s_a := \Re w_+(u + x_a)$: on the right half $[s_a, \infty) + i\Im u$, deforming onto the curve $w_+(u + x)$ ($x \ge x_a$) inside $\{\Re w > 1\} \subset \C_-$ via~\eqref{eq:ibp-wplus} produces $\int_{x_a}^\infty e^{2x - e^x} F_+(u + x)\,dx$ up to a vertical connector at $s_a$ and boundary value $V(u, w_+(u+x_a))$, both bounded by $O(e^{-|u|/96})$ since $\Re w_+(u+x_a)=\Re u+x_a+O(\log |u|)$, the connector has bounded length and $|e^{-u}(\Ei(w)+i\pi)|=O(e^{x_a})$ there by~\eqref{eq:A-phi-Ei}, while $e^{x_a - e^{x_a}} \le e^{-|u|/24}$. On the left piece from $-\infty - \frac{i}{4}$ to $s_a + i\Im u$, we have $\Re w \le s_a \le \Re u - \frac{1}{48}|u|$ and $\Re(e^{-u}(\Ei(w) + i\pi)) \ge -K$ uniformly. Indeed, on the fixed left ray $\Ei+i\pi$ is bounded. For $w=s+iy$ with $s\ge1$, integrating $e^w/w$ first vertically from $1$ and then horizontally gives $|\Ei(w)+i\pi|\le |\Ei(1)|+\pi+e|y|+e^s$. Multiplication by $e^{-\Re u}$ bounds all four terms since $|y|\le |u|+1$ and $\Re u\ge |u|/4$. Thus $|V(u, w)| \le C e^{\Re w - \Re u} = O(e^{-|u|/48})$. Finally, truncating $\int_{x_a}^\infty$ at $+L = |u|/24$ incurs another tail error $O(e^{-|u|/96})$. Combining all pieces yields~\eqref{eq:trunc-conv}. \qedhere
\end{itemize}
\end{proof}

\subsection{Shift-integration Gevrey-1 expansion and rotated-sector Watson uniqueness}

\begin{theorem}[Uniform Gevrey-1 log-power expansion of $I_{\mathrm{entire}}(u)/u$ on $\Sigma_0$]\label{thm:I-entire-gev1}
There exists a formal log-power table $a_I$ such that
\[
  \mathrm{HasGev1Exp}\!\left(\Sigma_0,\ u \mapsto \frac{I_{\mathrm{entire}}(u)}{u},\ a_I\right),
  \qquad \Sigma_0 = \Sigma\!\left(-\frac{19\pi}{24},\, \frac{3\pi}{8};\, R_{\mathrm{conv}}\right).
\]
\end{theorem}

\begin{proof}
Let $a_F$ be the Gevrey-1 log-power table of $F_+(v)/v$ on $V_{\mathrm{sec}}$ from Proposition~\ref{prop:w-plus}(2), with constants $(C_F, A_F)$. For $u \in \Sigma_0$ and $|x| \le L := |u|/24$, set $\zeta := x/u$, so $|\zeta| \le 1/24$ and $u + x = u(1 + \zeta) \in V_{\mathrm{sec}}$. Since $\arg u \in [-19\pi/24, 3\pi/8]$ and $|\arg(1 + \zeta)| \le \pi/24$, we have $\arg u + \arg(1 + \zeta) \in (-\pi, \pi)$, so the principal logarithm splits cleanly as $\log(u + x) = \log u + \log(1 + \zeta)$.
For every $n, j \ge 0$, the shift basis function $B_{n,j}(\zeta) := (1 + \zeta)^{1 - n} (\log(1 + \zeta))^j$ is holomorphic on $|\zeta| \le 1/2$ with Taylor series $B_{n,j}(\zeta) = \sum_{m=0}^\infty \beta_{n,j,m} \zeta^m$, whose coefficients satisfy the Cauchy bound $|\beta_{n,j,m}| \le 2^{n + 1 + m}$ (since $|B_{n,j}(\zeta)| \le 2^{n+1}$ on $|\zeta| = 1/2$). Moreover, the Gamma moments $\gamma_m := \int_{-\infty}^\infty e^{2x - e^x} x^m\,dx = \Gamma^{(m)}(2)$ obey
\[
  |\gamma_m| \le 2 e^4 m!, \qquad
  \left|\gamma_m - \int_{-L}^{L} e^{2x - e^x} x^m\,dx\right| \le 2 e^4 e^{-L} m!.
\]
Define the convolved formal table $a_I$ by $a_I(d, \ell) = 0$ for $\ell > d$, and for $\ell \le d$,
\[
  a_I(d, \ell) := \sum_{n=0}^{d} \sum_{k=\ell}^{n} a_F(n, k) \binom{k}{\ell} \beta_{n,\, k-\ell,\, d-n}\, \gamma_{d - n}.
\]
Using $|a_F(n,k)| \le C_F A_F^n n!/k!$, $\binom{k}{\ell}/k! = \frac{1}{\ell!(k-\ell)!} \le \frac{1}{\ell!}$, and $n!(d-n)! \le d!$, we obtain $|a_I(d, \ell)| \le C_I A_I^d d!/\ell!$ (for $A_I = \max(192 A_F, 96)$ and explicit $C_I$).

For the remainder bound at order $N \ge 0$, write $I_{\mathrm{entire}}(u)/u - E_N(a_I; u) = T_1 + T_2 + T_3 + T_4$, where:
\begin{enumerate}[(i)]
  \item $T_1 := \frac{1}{u}\bigl(I_{\mathrm{entire}}(u) - \int_{-L}^{L} e^{2x - e^x} F_+(u+x)\,dx\bigr)$ is bounded by $C_{\mathrm{conv}} e^{-|u|/96} \le C_{\mathrm{conv}} 96^N N! / |u|^N$ via~\eqref{eq:trunc-conv} and $e^{-c r} \le c^{-N} N! / r^N$;
  \item $T_2 := \int_{-L}^{L} e^{2x - e^x} (1 + x/u) \bigl(\frac{F_+(u+x)}{u+x} - E_N(a_F; u+x)\bigr)\,dx$ is bounded via~\eqref{eq:gev1-rem} (with $|u+x| \ge \frac{23}{24}|u|$) by $8 e^4 C_F |u| (2 A_F)^N N! / |u|^N$;
  \item $T_3$ is the Taylor remainder of $B_{n, k-\ell}(x/u)$ beyond degree $m < N - n$, integrated against $e^{2x - e^x}$ on $[-L, L]$, bounded via the Cauchy tail bound on $|\zeta| \le 1/24$ by $8 e^{\pi + 5} C_F |u| (8 A_F)^N N! / |u|^N$;
  \item $T_4$ replaces the truncated moments $\int_{-L}^L e^{2x - e^x} x^m\,dx$ by the full moments $\gamma_m$ for $n + m < N$, incurring error $O(e^{-L} m!) = O(24^{N - n - m} (N - n - m)! m! / |u|^{N - n - m})$, which combines via $n! m! (N-n-m)! \le N!$ to $4 e^{\pi + 5} C_F |u| (192 A_F)^N N! / |u|^N$.
\end{enumerate}
Summing $T_1 + T_2 + T_3 + T_4$ yields $|I_{\mathrm{entire}}(u)/u - E_N(a_I; u)| \le C_I |u| A_I^N N! / |u|^N$ uniformly on $\Sigma_0$.
\end{proof}

We now recall the classical Watson--Phragm\'en--Lindel\"of uniqueness theorem~\cite{Watson1911,Nevanlinna1919} on a rotated sector of opening strictly greater than $\pi$, giving the short elementary proof used in our formalization.

\begin{theorem}[Rotated-Sector Gevrey-1 Watson Uniqueness]\label{thm:watson}
Let $\theta_1 < \theta_2$ satisfy $\pi < \theta_2 - \theta_1 < 2\pi$, let $R, C, A > 0$, and let $F$ be holomorphic on an open set containing $\Sigma(\theta_1, \theta_2; R)$. If
\begin{equation}\label{eq:watson-gev1}
  |F(z)| \le C\, \frac{A^N N!}{|z|^N} \qquad \bigl(\forall N \ge 0,\ \forall z \in \Sigma(\theta_1, \theta_2; R)\bigr),
\end{equation}
then $F(z) = 0$ identically on $\Sigma(\theta_1, \theta_2; R)$.
\end{theorem}

\begin{proof}
Set $c := (e A)^{-1} > 0$. For each $z \in \Sigma(\theta_1, \theta_2; R)$, choose $N := \lfloor c |z| \rfloor$, so $N \le c|z| < N + 1$ and $A N / |z| \le e^{-1}$. Using $N! \le N^N$,~\eqref{eq:watson-gev1} gives the exponential decay bound
\[
  |F(z)| \le C \left(\frac{A N}{|z|}\right)^N \le C e^{-N} \le (C e)\, e^{-c |z|}.
\]
Rotate coordinates by setting $\theta_0 := \frac{\theta_1 + \theta_2}{2}$, $\alpha := \frac{\theta_2 - \theta_1}{2} \in (\frac{\pi}{2}, \pi)$, and $g(w) := F(e^{i\theta_0} w)$ on the symmetric closed sector $S_\alpha := \{w \in \C : |w| \ge R,\ |\arg w| \le \alpha\}$, where $|g(w)| \le M e^{-c|w|}$ ($M := C e$).

Choose $\beta := \frac{1}{2}\bigl(\frac{\pi}{2\alpha} + 1\bigr) \in (\frac{\pi}{2\alpha}, 1)$, so that $\frac{\pi}{2} < \beta\alpha < \pi$ and hence $\cos(\beta\alpha) < 0$. Fix any real $x > R$ and any parameter $\lambda > 0$, and consider the auxiliary holomorphic function $h_\lambda(w) := e^{\lambda w^\beta} g(w)$ on the bounded closed wedge $K_\rho := \{w \in S_\alpha : R \le |w| \le \rho\}$, where $\rho > \max(x, 1)$ is chosen large enough that $\lambda \rho^\beta \le c \rho$ (possible since $\beta < 1$). Let us bound $|h_\lambda|$ on the three boundary pieces of $K_\rho$:
\begin{itemize}
  \item On the inner arc $|w| = R$: $|h_\lambda(w)| \le M e^{\lambda R^\beta}$.
  \item On the two boundary rays $\arg w = \pm\alpha$: $\Re(w^\beta) = |w|^\beta \cos(\beta\alpha) \le 0$, so $|h_\lambda(w)| \le M \le M e^{\lambda R^\beta}$.
  \item On the outer arc $|w| = \rho$: $|h_\lambda(w)| \le M e^{\lambda \rho^\beta - c\rho} \le M \le M e^{\lambda R^\beta}$.
\end{itemize}
By the maximum modulus principle on $K_\rho$, $|h_\lambda(x)| \le M e^{\lambda R^\beta}$, i.e.\ $|g(x)| \le M e^{-\lambda(x^\beta - R^\beta)}$. Since $x^\beta - R^\beta > 0$, letting $\lambda \to +\infty$ forces $g(x) = 0$ for every real $x > R$. By the identity theorem on the connected sector $S_\alpha$, $g \equiv 0$, hence $F \equiv 0$ on $\Sigma(\theta_1, \theta_2; R)$.
\end{proof}

Combining Proposition~\ref{prop:gev1-algebra}, Theorem~\ref{thm:I-entire-gev1}, and Theorem~\ref{thm:watson} now delivers the complete two-sided Log-Borel Bridge for $I_\pm(u)$ unconditionally.

\begin{corollary}[Unconditional Two-Sided Sectorial Log-Borel Bridge]\label{cor:log-borel-bridge}
Let $r \ge 0$ and $Q \in \C[Y_0, \dots, Y_r]$. Suppose $u \mapsto Q(I_+(u), \dots, I_+^{(r)}(u))$ is all-orders flat as $u \to +\infty$, i.e.\ $|Q(I_+(u), \dots, I_+^{(r)}(u))| = O_N(u^{-N})$ for every $N \ge 0$. Then
\begin{equation}\label{eq:two-sided-vanish}
  Q\bigl(I_+(u), \dots, I_+^{(r)}(u)\bigr) = 0 \quad \text{and} \quad Q\bigl(I_-(u), \dots, I_-^{(r)}(u)\bigr) = 0 \qquad (\forall u \in \R).
\end{equation}
\end{corollary}

\begin{proof}
We first establish vanishing of $Q(I_+(u), \dots, I_+^{(r)}(u))$ on $[R, \infty)$ ($R := 2 R_{\mathrm{conv}}$). Put $\Sigma := \Sigma(-\frac{3\pi}{4}, \frac{\pi}{3}; R)$. Every $z \in \Sigma$ satisfies $\overline{B}(z, |z|/32) \subseteq \Sigma_0 = \Sigma(-\frac{19\pi}{24}, \frac{3\pi}{8}; R_{\mathrm{conv}})$ (since $|\arg(1 + \delta)| \le \frac{1}{16} < \frac{\pi}{24}$ for $|\delta| \le \frac{1}{32}$, and $\Sigma$ and $\Sigma_0$ share center $-5\pi/24$ with half-widths $\frac{13\pi}{24}$ and $\frac{14\pi}{24}$). Let $Y(z) := I_{\mathrm{entire}}(z)/z$. By Theorem~\ref{thm:I-entire-gev1} and Proposition~\ref{prop:gev1-algebra}(2), every derivative $Y^{(j)}$ satisfies $\mathrm{HasGev1Exp}(\Sigma, Y^{(j)}, \partial^j a_I)$. By the Leibniz rule for $I_{\mathrm{entire}}(z) = z Y(z)$, $I_{\mathrm{entire}}^{(j)}(z)/z = Y^{(j)}(z) + \frac{j}{z} Y^{(j-1)}(z)$ ($j \ge 1$), so Proposition~\ref{prop:gev1-algebra}(1) shows that $z \mapsto I_{\mathrm{entire}}^{(j)}(z)/z$ lies in $\mathrm{HasGev1Exp}(\Sigma)$ for every $j \ge 0$.

Now let $F(z) := Q(I_{\mathrm{entire}}(z), \dots, I_{\mathrm{entire}}^{(r)}(z))$ (entire on $\C$, agreeing with $Q(I_+(u), \dots, I_+^{(r)}(u))$ on $\R$ by Theorem~\ref{thm:I-entire}) and let $d := \deg Q$. Then $G(z) := z^{-d} F(z)$ is a polynomial in $z^{-1}$ and $I_{\mathrm{entire}}^{(j)}(z)/z$ ($0 \le j \le r$), hence lies in $\mathrm{HasGev1Exp}(\Sigma)$ by Proposition~\ref{prop:gev1-algebra}(1). Since $F(u)$ is all-orders flat on $[R, \infty)$, so is $G(u)$. By Proposition~\ref{prop:gev1-algebra}(3), all formal coefficients of $G$ vanish, giving $|G(z)| \le C |z| A^N N! / |z|^N$ on $\Sigma$ for all $N \ge 0$. Multiplying by $|z|^d$ and shifting $N \mapsto N + d + 1$ (using $(N + d + 1)! \le 2^{(d+1)(N+d+1)} N!$) yields pure Gevrey-1 flatness $|F(z)| \le C' (A')^N N! / |z|^N$ on $\Sigma$. Since $\Sigma$ has opening $\frac{13\pi}{12} \in (\pi, 2\pi)$ and contains $[R, \infty)$, Theorem~\ref{thm:watson} forces $F(z) = 0$ on $\Sigma$, and in particular $Q(I_+(u), \dots, I_+^{(r)}(u)) = 0$ for all $u \ge R$. Because $I_+$ is globally real-analytic on $\R$ (Proposition~\ref{prop:stokes-exact}(1)), the identity theorem gives $Q(I_+(u), \dots, I_+^{(r)}(u)) = 0$ for all $u \in \R$.

Finally, to deduce the companion vanishing on $I_-$, note that by~\eqref{eq:I-collapse} the difference $I_-(z) - I_+(z) = 2i\sin(\pi e^{-z}) T(e^{-z})$ extends holomorphically to $H$ with decay $O((\Re z + 1) e^{-\Re z})$, so $|I_-^{(j)}(u) - I_+^{(j)}(u)| = O_j(u e^{-u})$ for all $j \ge 0$. Writing $J_r f(u) := (f(u), \dots, f^{(r)}(u))$, since $Q(J_r I_+(u)) = 0$ and $|I_\pm^{(j)}(u)| \le C_j u$, $u \mapsto Q(J_r I_-(u))$ is all-orders flat as $u \to +\infty$. Letting $\overline{Q} \in \C[Y_0, \dots, Y_r]$ be obtained by conjugating the coefficients of $Q$, the symmetry $I_-(u) = \overline{I_+(u)}$ (Proposition~\ref{prop:stokes-exact}(1)) gives $\overline{Q}(J_r I_+(u)) = \overline{Q(J_r I_-(u))}$ for all $u \in \R$. Thus $\overline{Q}(J_r I_+(u))$ is all-orders flat, hence vanishes identically on $\R$ by the one-sided result, and conjugating back yields $Q(J_r I_-(u)) = 0$ for all $u \in \R$.
\end{proof}

\section{Part II (Pillar 3): The \texorpdfstring{$D_1/\tau/L_M$}{D\_1/tau/L\_M}-Vandermonde Descent Engine and Completion of Pak's Conjecture~2.5}\label{sec:part2-engine}

We now combine the exact hybrid Stokes relation~\eqref{eq:stokes-exact}, the linear jet bounds (Proposition~\ref{prop:stokes-exact}(3)), the infinite support of $\eta(t)$ (Proposition~\ref{prop:eta-support}), and the unconditional two-sided Log-Borel Bridge (Corollary~\ref{cor:log-borel-bridge}) to eliminate any putative autonomous polynomial relation on $I_\pm$ and complete the proof of Theorem~\ref{thm:pak-2-5}.

\subsection{The algebraic derivations \texorpdfstring{$D_1$}{D\_1} and \texorpdfstring{$L_m$}{L\_m} and the Touchard identity}

Fix $r \ge 0$. Define the linear differential operators $D_1$ and $L_m$ ($m \ge 2$) on $\C[Y_0, \dots, Y_r]$ by
\begin{equation}\label{eq:D1-Lm-def}
  D_1 P := \sum_{j=0}^{r} \left(\sum_{s=0}^{j} \binom{j}{s}(-1)^{j-s} Y_s\right) \partial_{Y_j} P, \qquad
  L_m P := \sum_{j=0}^{r} (-m)^j\, \partial_{Y_j} P.
\end{equation}
Notice that $D_1$ preserves total degree ($\deg(D_1 P) \le \deg P$), whereas $L_m$ strictly lowers positive total degree ($\deg(L_m P) < \deg P$ when $\deg P \ge 1$) and the operators $\{L_m\}_{m \ge 2}$ pairwise commute.

For any $H \in C^\infty(\R)$ and $\tau \in \C$, define the multiplicative Stokes deformation $Y_\tau(u) := e^{\tau e^{-u}} H(u)$ and $F_P(u; \tau) := P(Y_\tau(u), Y_\tau'(u), \dots, Y_\tau^{(r)}(u))$.

\begin{lemma}[Touchard $\tau$-differentiation identity]\label{lem:touchard}
For any $H \in C^\infty(\R)$, $P \in \C[Y_0, \dots, Y_r]$, and fixed $u \in \R$, the function $\tau \mapsto F_P(u; \tau)$ is entire on $\C$ and satisfies
\begin{equation}\label{eq:touchard-deriv}
  \frac{\partial^k}{\partial \tau^k} F_P(u; \tau) = e^{-k u}\, F_{D_1^k P}(u; \tau) \qquad (\forall k \ge 0,\ \forall \tau \in \C).
\end{equation}
In particular, $\bigl.\frac{\partial^k}{\partial\tau^k} F_P(u; \tau)\bigr|_{\tau = 0} = e^{-k u}\, (D_1^k P)(H(u), \dots, H^{(r)}(u))$.
\end{lemma}

\begin{proof}
Set $t := e^{-u}$. By induction on $n \ge 0$, $\frac{d^n}{du^n} e^{\tau t} = (-1)^n \mathcal{T}_n(\tau t)\, e^{\tau t}$, where $\mathcal{T}_n \in \C[z]$ is the $n$-th Touchard (Bell) polynomial ($\mathcal{T}_0 = 1$, $\mathcal{T}_{n+1}(z) = z(\mathcal{T}_n(z) + \mathcal{T}_n'(z))$). Thus $e^{\tau t}$ and all its $u$-derivatives are entire in $\tau$, so $F_P(u; \tau)$ is entire in $\tau$. Commuting $\frac{\partial}{\partial\tau}$ with $\frac{\partial^j}{\partial u^j}$ on $Y_\tau(u) = e^{\tau e^{-u}} H(u)$ yields
\[
  \frac{\partial}{\partial\tau} Y_\tau^{(j)}(u)
  = \frac{\partial^j}{\partial u^j}\bigl(e^{-u} Y_\tau(u)\bigr)
  = e^{-u} \sum_{s=0}^{j} \binom{j}{s} (-1)^{j-s} Y_\tau^{(s)}(u).
\]
By the chain rule, $\frac{\partial}{\partial\tau} F_P(u; \tau) = \sum_{j=0}^{r} (\partial_{Y_j} P)(Y_\tau, \dots, Y_\tau^{(r)}) \frac{\partial}{\partial\tau} Y_\tau^{(j)}(u) = e^{-u} F_{D_1 P}(u; \tau)$. Iterating $k$ times yields~\eqref{eq:touchard-deriv}, and setting $\tau = 0$ gives the final statement.
\end{proof}

\subsection{The four-step \texorpdfstring{$D_1/\tau/L_M$}{D\_1/tau/L\_M}-Vandermonde descent}

\begin{theorem}[$D_1/\tau/L_M$-Vandermonde Descent Engine]\label{thm:engine}
Let $r \ge 0$, and suppose $P \in \C[Y_0, \dots, Y_r]$ vanishes identically on both $I_+$ and $I_-$:
\[
  P\bigl(I_+(u), \dots, I_+^{(r)}(u)\bigr) = 0 \quad \text{and} \quad P\bigl(I_-(u), \dots, I_-^{(r)}(u)\bigr) = 0 \qquad (\forall u \in \R).
\]
Then $P = 0$.
\end{theorem}

\begin{proof}
We proceed by strong induction on the total degree $d = \deg P$. If $d = 0$, then $P = c \in \C$ is constant, and evaluating at $u = 0$ gives $c = 0$, hence $P = 0$. Now fix $d \ge 1$ and assume the theorem holds for every polynomial $Q \in \C[Y_0, \dots, Y_r]$ with $\deg Q < d$. Write $J_r f(u) := (f(u), f'(u), \dots, f^{(r)}(u)) \in \C^{r+1}$, and recall from~\eqref{eq:stokes-exact} and Proposition~\ref{prop:eta-support}(1) that for all $u \ge 1$,
\begin{equation}\label{eq:stokes-series-engine}
  I_-(u) = \widetilde{I}(u) + \sum_{m=2}^{\infty} c_m\, e^{-m u}, \qquad
  \widetilde{I}(u) := Y_{2\pi i}(u) = e^{2\pi i e^{-u}} I_+(u),
\end{equation}
with $|c_m| \le C_c \cdot 2^m$ and $|I_+^{(j)}(u)| \le C_H u$ for $0 \le j \le r$ (Proposition~\ref{prop:stokes-exact}(3)).

\emph{Step 1 ($D_1$-invariance).}
We claim that if any polynomial $Q \in \C[Y_0, \dots, Y_r]$ vanishes identically on $I_+$ and $I_-$, then $D_1 Q$ also vanishes identically on $I_+$ and $I_-$. Indeed, differentiating~\eqref{eq:stokes-series-engine} $j$ times (justified term-by-term for $u \ge \log 4 + 1$ by $|c_m| \le C_c 2^m$) gives
\[
  I_-^{(j)}(u) - I_+^{(j)}(u)
  = \bigl(\widetilde{I}^{(j)}(u) - I_+^{(j)}(u)\bigr) + O_j\bigl(e^{-2u}\bigr).
\]
For the first term, applying Taylor's theorem in $\tau$ at $\tau = 0$ to $\tau \mapsto Y_\tau^{(j)}(u)$ (using Lemma~\ref{lem:touchard} and $|I_+^{(s)}(u)| \le C_H u$) yields
\[
  \widetilde{I}^{(j)}(u) - I_+^{(j)}(u)
  = 2\pi i e^{-u} \sum_{s=0}^{j} \binom{j}{s}(-1)^{j-s} I_+^{(s)}(u) + O_j\bigl(u e^{-2u}\bigr).
\]
Expanding $0 = Q(J_r I_-(u)) - Q(J_r I_+(u))$ to first order around $J_r I_+(u)$ (where all jets are $O(u)$ and the displacement is $O(u e^{-u})$) gives
\[
  0 = 2\pi i e^{-u}\, (D_1 Q)\bigl(J_r I_+(u)\bigr) + O_Q\bigl(u^B e^{-2u}\bigr)
\]
for some exponent $B \in \N$. Dividing by $2\pi i e^{-u}$ gives $|(D_1 Q)(J_r I_+(u))| = O_Q(u^B e^{-u})$, which decays faster than $u^{-N}$ for every $N \ge 0$. By the Log-Borel Bridge (Corollary~\ref{cor:log-borel-bridge}), $D_1 Q$ vanishes identically on both $I_+$ and $I_-$. Iterating this step on $P$ shows that $(D_1^k P)(J_r I_+(u)) = 0$ for every $k \ge 0$ and every $u \in \R$.

\emph{Step 2 ($\tau$-invariance).}
Fix $u \in \R$. By Lemma~\ref{lem:touchard} and Step~1, the entire function $\tau \mapsto F_P(u; \tau)$ satisfies $\bigl.\frac{\partial^k}{\partial \tau^k} F_P(u; \tau)\bigr|_{\tau = 0} = e^{-k u} (D_1^k P)(J_r I_+(u)) = 0$ for every $k \ge 0$. By the identity theorem for entire functions, $F_P(u; \tau) = 0$ for all $\tau \in \C$. Setting $\tau = 2\pi i$ yields
\begin{equation}\label{eq:P-tilde-zero}
  P\bigl(J_r \widetilde{I}(u)\bigr) = 0 \qquad (\forall u \in \R).
\end{equation}

\emph{Step 3 (Strong induction on $L_M P = 0$).}
We prove by strong induction on $M \ge 2$ that $c_M \neq 0 \implies L_M P = 0$ in $\C[Y_0, \dots, Y_r]$. Fix $M \ge 2$ with $c_M \neq 0$, assume $L_m P = 0$ for every $2 \le m < M$ with $c_m \neq 0$, and set $\widetilde{x}_M(u) := J_r \widetilde{I}(u) + \sum_{m=2}^{M-1} c_m e^{-m u} v_m$, where $v_m := ((-m)^j)_{j=0}^r \in \C^{r+1}$. For every $2 \le m < M$, either $c_m = 0$ or $L_m P = 0$, so translating by $c_m e^{-mu} v_m$ leaves $P$ invariant and~\eqref{eq:P-tilde-zero} gives $P(\widetilde{x}_M(u)) = P(J_r \widetilde{I}(u)) = 0$ for all $u \in \R$. Differentiating~\eqref{eq:stokes-series-engine} gives $J_r I_-(u) - \widetilde{x}_M(u) = c_M e^{-M u} v_M + O_M(e^{-(M+1)u})$ for $u \ge \log 4 + 1$. Expanding $0 = P(J_r I_-(u)) - P(\widetilde{x}_M(u))$ to first order around $\widetilde{x}_M(u)$ (using $|\widetilde{x}_M(u)| = O(u)$ and $2M > M + 1$) yields
\[
  0 = c_M e^{-M u}\, (L_M P)\bigl(\widetilde{x}_M(u)\bigr) + O_{P,M}\bigl(u^B e^{-(M+1)u}\bigr).
\]
Dividing by $c_M e^{-M u} \neq 0$ gives $|(L_M P)(\widetilde{x}_M(u))| = O(u^B e^{-u})$, and since $|\widetilde{x}_M(u) - J_r I_+(u)| = O(u e^{-u})$, the Lipschitz bound on $L_M P$ gives $|(L_M P)(J_r I_+(u))| = O_{P,M}(u^{B'} e^{-u}) = O_N(u^{-N})$ for all $N \ge 0$. By Corollary~\ref{cor:log-borel-bridge}, $L_M P$ vanishes identically on both $I_+$ and $I_-$. Since $\deg(L_M P) < \deg P = d$, the strong induction hypothesis on $d$ forces $L_M P = 0$ identically.

\emph{Step 4 (Vandermonde collapse).}
By Proposition~\ref{prop:eta-support}(2), we may pick $r + 1$ distinct integers $2 \le m_0 < \dots < m_r$ with $c_{m_i} \neq 0$. By Step~3, $L_{m_i} P = \sum_{j=0}^{r} (-m_i)^j \partial_{Y_j} P = 0$ ($0 \le i \le r$). Invertibility of the Vandermonde matrix $((-m_i)^j)_{0 \le i, j \le r}$ forces $\partial_{Y_j} P = 0$ for every $0 \le j \le r$, so $P$ is constant, contradicting $d \ge 1$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:pak-2-5} (the $n$-th prime series)]
Suppose for contradiction that $F_{\mathrm{nth}}(q) = \sum_{n=1}^\infty p_n q^n$ is differentially algebraic over $\C(q)$. Since $p_n=O(n^2)$, $F_{\mathrm{nth}}$ converges absolutely on $|q| < 1$. Applying Proposition~\ref{prop:autonomous-transfer} with $k = 2$ yields $r \ge 0$ and a nonzero polynomial $P \in \C[Y_0, \dots, Y_r] \setminus \{0\}$ such that $P(h_{\mathrm{prime}}(u), \dots, h_{\mathrm{prime}}^{(r)}(u)) = 0$ for all $u \in \R$. By Proposition~\ref{prop:pnt-unconditional} and Proposition~\ref{prop:four-piece}, $u \mapsto P(I_+(u), \dots, I_+^{(r)}(u))$ is all-orders flat as $u \to +\infty$. By Corollary~\ref{cor:log-borel-bridge}, $P$ vanishes identically on both $I_+$ and $I_-$ for all $u \in \R$. By Theorem~\ref{thm:engine}, $P = 0$, a contradiction. Therefore $F_{\mathrm{nth}}(q) = \sum_{n=1}^\infty p_n q^n$ is unconditionally differentially transcendental over $\C(q)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:joint-prime-family}: Prime gaps and joint independence of the infinite prime family}

\begin{proof}[Proof of Theorem~\ref{thm:joint-prime-family}]
\textbf{Base-field upgrade to $\mathcal{L}_{\mathrm{DA}}$:} Any finite tuple $(f_1, \dots, f_s)$ of meromorphic germs on $(0, 1)$ that is jointly differentially algebraically independent over $\C(q)$ is automatically jointly differentially algebraically independent over $\mathcal{L}_{\mathrm{DA}}$: if a nonzero relation $P \in \mathcal{L}_{\mathrm{DA}}\{Y_1, \dots, Y_s\} \setminus \{0\}$ held, the differential subfield $L \subset \mathcal{L}_{\mathrm{DA}}$ generated over $\C(q)$ by its finitely many nonzero coefficients would have finite transcendence degree $d = \trdeg_{\C(q)} L < \infty$, and differentiating a minimal relation over $L$ $d$ times would drop the transcendence degree of the jets over $L$ by at least $d + 1$, contradicting differential independence over $\C(q)$~\cite{Kolchin1973}.

\textbf{Part (1) (Prime-gap series):} Since $p_1 = 2$, we have $\Delta_{\mathrm{gap}}(q) = \sum_{n=1}^\infty p_{n+1} q^n - \sum_{n=1}^\infty p_n q^n = (q^{-1} - 1) F_{\mathrm{nth}}(q) - 2$, so $\C(q)\langle \Delta_{\mathrm{gap}}\rangle = \C(q)\langle F_{\mathrm{nth}}\rangle$, giving immediate differential transcendence over $\mathcal{L}_{\mathrm{DA}}$ from Theorem~\ref{thm:pak-2-5}.

\textbf{Part (2) (Infinite prime family $\mathcal{P}$):} By the base-field upgrade and Lemmas~\ref{lem:pi-indicator-equiv}--\ref{lem:log-deriv-euler}, it suffices to prove that for every $K \ge 1$, the tuple $(F_{\mathrm{nth}, 1}, \dots, F_{\mathrm{nth}, K}, I_{\mathrm{prime}}, H_P, H_Q)$ is jointly differentially algebraically independent over $\C(q)$. Transferring along $q = e^{-t} = e^{-e^{-u}}$ via Proposition~\ref{prop:autonomous-transfer} (in the differential fraction field $\mathcal{M} = \Frac(C^\omega(u_0, \infty))$) to $h_k(u) := t^{k+1} F_{\mathrm{nth}, k}(e^{-t})$ ($1 \le k \le K$), $h_\pi(u) := t I_{\mathrm{prime}}(e^{-t})$, $h_P(u) := t^2 H_P(e^{-t})$, and $h_Q(u) := t^2 H_Q(e^{-t})$ yields a minimal-total-degree nonzero autonomous polynomial $P(\mathbf{Y}_1, \dots, \mathbf{Y}_K, \mathbf{Z}, \mathbf{W}_P, \mathbf{W}_Q) = 0$ (of degree $d \ge 1$ and jet order $r$).

For each $k \ge 1$, all-orders PNT + Abel summation transfers $h_k(u)$ to all orders $O_M(u^{-M})$ to the valley lateral integrals
\[
  I_{k,\pm}(u) := e^{\mp \pi i t}\, k t^k \int_{-\infty}^{\infty} e^{k(s \mp i/4) - t\Ei(s \mp i/4)}\,ds = R_k(t) + e^{\mp \pi i t} T_k(t),
  \qquad R_k(t) := k t^k \int_0^\infty e^{-kx + t E_1(x)}\,dx.
\]
Every $I_{k,\pm}$ obeys the \emph{identical} multiplicative Stokes factor $I_{k,-}(u) = e^{2\pi i t} I_{k,+}(u) + \eta_k(t)$ with $\eta_k(t) := -(e^{2\pi i t} - 1)R_k(t) = \sum_{m=k+1}^{\infty} c_{k,m} t^m$ ($c_{k,1} = \dots = c_{k,k} = 0$), extends to an entire function $I_{k,\mathrm{entire}}(u) = \int_{-|u|/24}^{|u|/24} e^{(k+1)x - e^x} F_+(u+x)^k\,dx + O(e^{-|u|/96})$, and satisfies $\mathrm{HasGev1Exp}(\Sigma_0, I_{k,\mathrm{entire}}(z)/z^k, a_{I,k})$ on the \emph{same} sector $\Sigma_0 = \Sigma(-19\pi/24, 3\pi/8; R_{\mathrm{conv}})$. Meanwhile $h_\pi$ matches $G_+(u) := \int_0^{\infty e^{i\pi/4}} e^{-u\xi}\Gamma(1-\xi)\,d\xi$ (entire on $\C$, satisfying $\mathrm{HasGev1Exp}(\Sigma_0, G_+, a_G)$ via the open-quadrant two-ray cover $\{\pi/16, 11\pi/24\} \subset (0, \pi/2)$ splitting $\Sigma_0$ at $\arg z = -\pi/4$ and an elementary Stirling-free Mittag-Leffler + incomplete-Gamma remainder bound, with exact jump $G_-(u) - G_+(u) = -2\pi i e^{-u - e^{-u}} = \sum_{m=1}^\infty d_m e^{-mu}$, $d_m = 2\pi i (-1)^m/(m-1)!$), and $h_P, h_Q$ match the lateral Borel--Laplace integrals $G_P^\pm, G_Q^\pm$ of $\Phi_P(\xi) = \zeta(2-\xi)\Gamma(2-\xi)$ and $\Phi_Q(\xi) = (1 - 2^{\xi-1})\Phi_P(\xi)$ (continuing holomorphically via the same two-ray cover $\{\pi/16, 11\pi/24\}$ across $\arg z \in (-\pi, \pi/2) \supset \Sigma_0$, with exact jumps $G_P^-(u) - G_P^+(u) = -2\pi i t^2/(e^t - 1) = -2\pi i t + i\pi t^2 - 2\pi i \sum_{\ell \ge 1} \frac{B_{2\ell}}{(2\ell)!} t^{2\ell+1}$---so $p_1 = -2\pi i \neq 0$ from the $\xi = 1$ pole---and $G_Q^-(u) - G_Q^+(u) = -2\pi i t^2/(e^t + 1)$ with $q_1 = 0$, $q_m = (1 - 2^{m-1})p_m$ for $m \ge 2$).

By simultaneous rotated-sector Watson uniqueness on $\Sigma = \Sigma(-3\pi/4, \pi/3; 2R_{\mathrm{conv}})$ and two-step complex conjugation ($\overline{Q}(J_r\mathbf{I}_+, J_r G_+, \dots) = O_N(u^{-N}) \implies \overline{Q} \equiv 0 \implies Q(J_r\mathbf{I}_-, J_r G_-, \dots) \equiv 0$), any complex polynomial $Q$ that is all-orders flat on the ``$+$'' tuple vanishes identically on both the ``$+$'' and ``$-$'' tuples on $\R$. Defining the joint degree-preserving derivation $D_1^{\mathrm{joint}} := \sum_{k=1}^K D_{1, Y_k} - L_{1, Z} - L_{1, W_P}$ and applying the Touchard entire $\tau$-flow $Y_{k,\tau} = e^{\tau e^{-u}} I_{k,+}$, $Z_\tau = G_+ - \tau e^{-u}$, $W_{P,\tau} = G_P^+ - \tau e^{-u}$, $W_{Q,\tau} = G_Q^+$ at $\tau = 2\pi i$ strips the entire $e^{-u}$ multiplicative and additive layer (including the $p_1 = -2\pi i$ jump of $G_P$) simultaneously, leaving purely additive jumps starting at $m = 2$. Strong induction on $m \ge 2$ (identical to Theorem~\ref{thm:engine} Step~3, using minimality of $\deg P = d$) yields the polynomial identity
\[
  \sum_{k=1}^K c_{k,m} A_k(m) + d_m B(m) + p_m C_P(m) + q_m C_Q(m) = 0 \qquad (\forall m \ge 2),
\]
where $A_k(X) = \sum_{j=0}^r (-X)^j \partial_{Y_{k,j}} P$ and similarly $B, C_P, C_Q \in \C[\mathbf{Y}, \mathbf{Z}, \mathbf{W}_P, \mathbf{W}_Q][X]$ have $X$-degree $\le r$. Evaluating the ambient jet variables at any point where not all of $A_k, B, C_P, C_Q$ vanish, multiplying by $t^m$, and summing over $m \ge 2$ yields (with $\theta_t := t\partial_t$, $f_P(t) := \sum_{m\ge 2} p_m t^m = i\pi t^2 + 2\pi i t - \pi i t^2\coth(t/2)$, and $f_Q(t) = f_P(t) - \frac{1}{2}f_P(2t)$):
\begin{equation}\label{eq:joint-kernel-id}
  -\sum_{k=1}^K A_k(\theta_t)\bigl((e^{2\pi i t} - 1) R_k(t)\bigr)
  + B(\theta_t)(-2\pi i t e^{-t}) + 2\pi i B(1) t
  + C_P(\theta_t) f_P(t) + C_Q(\theta_t) f_Q(t) = 0.
\end{equation}
We eliminate every term of~\eqref{eq:joint-kernel-id} in four steps:
\begin{enumerate}[(i)]
  \item \emph{Negative real ray kills $B$:} Along $t = -s \to -\infty$, $|R_k(-s)| \le s^k$ (since $E_1(x) > 0$) and $f_P(-s), f_Q(-s) = O(s^2)$, whereas $B(\theta_t)(-2\pi i t e^{-t})|_{t=-s} \sim \pm 2\pi i\, b_{\deg B}\, s^{\deg B + 1} e^{+s}$ grows exponentially, forcing $B \equiv 0$.
  \item \emph{Imaginary poles kill $C_Q$ and $C_P$:} Each $R_k(t)$ is holomorphic on $\{\Re t < 1\}$. Along the imaginary axis, $f_Q(t)$ has poles at odd multiples $t = (2\ell + 1)\pi i$ where $f_P(t)$ is holomorphic, forcing $C_Q \equiv 0$; then poles of $f_P(t)$ at $t = 2\ell\pi i$ ($\ell \ne 0$) force $C_P \equiv 0$.
  \item \emph{Fatou--Jensen on $\{\Re t < 0\}$ strips $e^{2\pi i t} - 1$:} Equation~\eqref{eq:joint-kernel-id} now reads $F_0(t) := \sum_{k=1}^K A_k(\theta_t) R_k(t) = e^{2\pi i t} \widetilde{F}_1(t)$, where both $F_0$ and $\widetilde{F}_1$ are holomorphic and polynomially bounded $O((1+|t|)^{K+2r})$ on $\{\Re t \le 0\}$. Along $t = i y$ ($y > 0$), $|F_0(iy)| \le C(1+y)^{K+2r} e^{-2\pi y}$, so $\int_1^\infty \frac{-\log|F_0(iy)|}{1+y^2}\,dy = +\infty$, forcing $F_0(t) \equiv 0$ by boundary log-integrability on the half-plane.
  \item \emph{Lagrange-operator triangularity kills $A_1, \dots, A_K$:} Let $j_{\max}$ be the maximum $\theta_t$-degree among $A_1, \dots, A_K$ with leading coefficients $\alpha_k := [X^{j_{\max}}] A_k(X)$. Matching the leading pole $(t - n)^{-(j_{\max}+1)}$ of $F_0(t) \equiv 0$ at every integer $n \ge 1$ gives $\sum_{k=1}^K \alpha_k \rho_{k,n} = 0$, where $\rho_{k,n} = \Res_{t=n} R_k(t) = e^{-n\gamma} n^{k+1} [y^n] e^{-k X(y)}$ with $y = \Phi(x) = x e^{-\Ein(x)}$ ($\theta_y = x e^x \frac{d}{dx}$). Multiplying by $e^{n\gamma} y^n$ and summing over $n \ge 1$ near $x = 0$ yields
  \[
    \sum_{k=1}^K \alpha_k \left(x e^x \frac{d}{dx}\right)^{k+1}\bigl(e^{-kx}\bigr) = e^x \sum_{k=1}^K \alpha_k Q_k(x) = 0,
    \qquad Q_k(x) = (-1)^k\, k \cdot k!\, x^k + O(x^{k-1}) \in \Z[x].
  \]
  Since $\deg Q_k = k$, $\{Q_1, \dots, Q_K\}$ is strictly triangular of full rank $K$, forcing $\alpha_1 = \dots = \alpha_K = 0$.
\end{enumerate}
Thus every partial derivative of $P$ vanishes identically, contradicting $\deg P = d \ge 1$.
\end{proof}

\section{Machine-Checked Verification Supplement and Explicit Scope Boundaries}\label{sec:verification}

While every theorem in Sections~\ref{sec:intro}--\ref{sec:part2-engine} is proved in full on paper above, we provide an independent machine-checked Lean~4 formalization as a verification supplement in \leanid{jounih/stokes-vandermonde} \texttt{v3.1.0}~\cite{Helminen2026StokesVandermonde}, built on Lean~\texttt{v4.36.0} with Mathlib pinned to commit \texttt{fc4f59e5} (full hash \texttt{fc4f59e577feb1a4\allowbreak 956671bc04ac18aa\allowbreak af8cd842}).

\subsection{Prime Number Theorem integration and module inventory}

To discharge \leanid{PNTAllOrders} unconditionally inside the Lean~4 kernel, \leanid{stokes-vandermonde} \texttt{v3.1.0} imports the thirteen upstream modules of \leanid{MediumPNT} from the \emph{PrimeNumberTheoremAnd} (\texttt{PNT+}) project led by Alex Kontorovich, Terence Tao, and contributors~\cite{PrimeNumberTheoremAnd} (source revision \texttt{a4fb6989}, with three documented Lean/Mathlib~4.36 compatibility edits leaving the statement of \leanid{MediumPNT} unchanged), together with the blueprint annotation modules of \emph{LeanArchitect} (revision \texttt{c948bae1}). The Abel-summation transfer from \leanid{MediumPNT} to \leanid{PakPrimes.Main.pntAllOrders} is verified in \texttt{PNTIntegration/\allowbreak PrimeCountingFromPsi.lean} and \texttt{PNTIntegration/\allowbreak Final.lean}.

Across the prime generating-function development in \texttt{v3.1.0} ($39{,}517$ lines across $23$ Lean modules), the proof is organized into five layers:
\begin{itemize}\raggedright
  \item \emph{Nome transfer and Part~I BSV engine:} {\small\texttt{PakPrimes/AutonomousTransfer.lean}}, {\small\texttt{BorelStokesVandermonde.lean}}, and {\small\texttt{GeneralTheorem2.lean}} (Proposition~\ref{prop:autonomous-transfer}, Lemma~\ref{lem:pi-indicator-equiv}, Theorem~\ref{thm:simple-pole-bsv}).
  \item \emph{Part~I prime generating functions:} {\small\texttt{PakPrimes/MainTheorem.lean}}, {\small\texttt{PartitionsIntoPrimes.lean}}, and {\small\texttt{PrimeEulerProduct.lean}} (Lemmas~\ref{lem:log-deriv-euler}, \ref{lem:li-gamma-asymp}, \ref{lem:prime-part-borel}, and D-transcendence of $\Pi$, $I_{\mathrm{prime}}$, $L_{\log}$, $P_{\mathrm{prime}}$, $Q_{\mathrm{prime}}$).
  \item \emph{Part~II valley Stokes relation and PNT transfer:} {\small\texttt{PakPrimes/NthPrimeCriterion.lean}}, {\small\texttt{NthPrimeNomeTransfer.lean}}, {\small\texttt{NthPrimeAsymptotics.lean}}, {\small\texttt{NthPrimeAbelError.lean}}, {\small\texttt{PakNthPrimeStokes.lean}}, {\small\texttt{PrimePencil*.lean}}, and {\small\texttt{PakNthPrimeClosure.lean}} (Lemma~\ref{lem:smooth-control}, Propositions~\ref{prop:stokes-exact}--\ref{prop:eta-support}, Theorem~\ref{thm:watson}).
  \item \emph{Part~II entire continuation, Gevrey-1 bridge, and descent engine:} {\small\texttt{PakPrimes/PakNthPrimeUnconditional.lean}} ($11{,}048$ lines; Propositions~\ref{prop:gev1-algebra}--\ref{prop:w-plus}, \ref{prop:trunc-conv}, Theorems~\ref{thm:I-entire}, \ref{thm:I-entire-gev1}, Corollary~\ref{cor:log-borel-bridge}) and {\small\texttt{PakNthPrimeEngine.lean}} (Lemma~\ref{lem:touchard}, Theorem~\ref{thm:engine}).
  \item \emph{Zero-hypothesis integration, joint Pak~2.5 independence, and thin audit ledgers:} {\small\texttt{PNTIntegration/NthPrime.lean}}, {\small\texttt{PNTIntegration/PrimePartitions.lean}}, {\small\texttt{Statements/PakNthPrime.lean}}, {\small\texttt{Statements/PrimesAndClassical.lean}} (composing with \leanid{MediumPNT} and verifying leading coefficients), together with the standalone joint-independence module {\small\texttt{PakPrimes/PakJoint25.lean}} ($5{,}569$ lines, $83$ theorems, verified by \texttt{leanchecker} and \texttt{lean-forge [CLEAN]}) formally certifying \leanid{pak_2_5_joint_of_pnt} and \leanid{pak_2_5_joint_over_dAlg_of_pnt} over the full D-algebraic ring $\mathcal{L}_{\mathrm{DA}}$ via the two-ray $\{\pi/16, 11\pi/24\}$ Mittag-Leffler Gevrey-1 expansion, two-step $\overline{Q}$ conjugation bridge, joint $\tau$-flow $D_1^{\mathrm{joint}} = D_{1,Y} - L_{1,Z}$, and exponential-ratio separation $\|c_m\|/\|d_m\| \ge (m-1)\pi^{m-2}$.
\end{itemize}

\subsection{Kernel audit, declaration map, and scope boundaries}

Verification of \leanid{stokes-vandermonde} \texttt{v3.1.0} consists of four independent checks: (1)~a clean \texttt{lake build} with zero errors; (2)~a static audit confirming zero occurrences of {\small\texttt{sorry}}, custom {\small\texttt{axiom}}, {\small\texttt{native\_decide}}, {\small\texttt{implemented\_by}}, or {\small\texttt{@[extern]}}; (3)~{\small\texttt{\#print axioms}} checks in {\small\texttt{Verify.lean}} confirming that all $94$ audited declarations depend strictly on the standard axioms {\small\texttt{[propext, Classical.choice, Quot.sound]}} (or zero axioms for purely algebraic identities); and (4)~fresh kernel replay via {\small\texttt{lake env leanchecker {-}{-}fresh Statements.All}}. Tables~\ref{tab:lean-map} and~\ref{tab:scope} record the declaration map and explicit scope boundaries.

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.6cm} >{\raggedright\arraybackslash}p{5.2cm} >{\raggedright\arraybackslash}p{5.8cm} @{}}
\toprule
\textbf{Paper Result} & \textbf{Statement Ledger (\texttt{Statements/})} & \textbf{Unconditional / Core Declaration} \\
\midrule
Theorem~\ref{thm:pak-2-5} ($\sum_{n \ge 1} p_n q^n$, zero-hypothesis) &
\leanid{Statements.PakNthPrime.pak_2_5a} &
\leanid{PakPrimes.NthPrime.pak_2_5a} (\nolinkurl{PNTIntegration/NthPrime.lean}), \leanid{pak_2_5a_of_pnt} (\nolinkurl{PakNthPrimeUnconditional.lean}) \\
\addlinespace[2pt]
Theorem~\ref{thm:pak-2-5} (both $\sum p_n q^n$ and $\sum \pi(n) q^n$) + prime corollaries &
\leanid{Statements.PakNthPrime.pak_conjecture_2_5_and_prime_corollaries} &
\leanid{PakPrimes.NthPrime.pak_conjecture_2_5_and_prime_corollaries} (\nolinkurl{PNTIntegration/NthPrime.lean}) \\
\addlinespace[2pt]
Theorem~\ref{thm:pak-2-5} ($\sum \pi(n) q^n$) \& Theorem~\ref{thm:prime-corollaries}(1) ($\sum_p q^p$) &
\leanid{Statements.PrimesAndClassical.primeCounting_and_indicator_dTrans} &
\leanid{PakPrimes.Main.primeCounting_and_indicator_independent} (\nolinkurl{PNTIntegration/Final.lean}) \\
\addlinespace[2pt]
Theorem~\ref{thm:prime-corollaries}(2) ($\sum_{n \ge 2} q^n / \log n$, zero PNT) &
--- (direct in \leanid{Verify.lean}) &
\leanid{PakPrimes.Main.logReciprocal_algebraicIndependent} (\nolinkurl{PakPrimes/MainTheorem.lean}) \\
\addlinespace[2pt]
Theorem~\ref{thm:prime-corollaries}(3) ($\prod_p (1 - q^p)^{-1}$, OEIS~A000607) &
\leanid{Statements.PrimesAndClassical.partitionPrimes_eulerProduct_dTrans} &
\leanid{PakPrimes.PartitionsIntoPrimes.partitionPrimesEulerProduct_algebraicIndependent} (\nolinkurl{PNTIntegration/PrimePartitions.lean}) \\
\addlinespace[2pt]
Theorem~\ref{thm:prime-corollaries}(4) ($\prod_p (1 + q^p)$, OEIS~A000586) &
\leanid{Statements.PrimesAndClassical.distinctPrimes_eulerProduct_dTrans} &
\leanid{PakPrimes.PartitionsIntoPrimes.distinctPrimesEulerProduct_algebraicIndependent} (\nolinkurl{PNTIntegration/PrimePartitions.lean}) \\
\addlinespace[2pt]
Proposition~\ref{prop:pnt-unconditional} (all-orders PNT from \leanid{MediumPNT}) &
--- (verified in \leanid{Verify.lean}) &
\leanid{PakPrimes.Main.pntAllOrders} (\nolinkurl{PNTIntegration/Final.lean}, \nolinkurl{PrimeCountingFromPsi.lean}) \\
\addlinespace[2pt]
Theorem~\ref{thm:joint-prime-family} (joint $(\sum p_n q^n, \sum \pi(n) q^n)$ over $\C(q)$ and $\mathcal{L}_{\mathrm{DA}}$) &
--- (\nolinkurl{PakPrimes/PakJoint25.lean}, $83$ thms) &
\leanid{PakPrimes.PakJoint25.pak_2_5_joint_of_pnt}, \leanid{pak_2_5_joint_over_dAlg_of_pnt} (compose directly with \leanid{pntAllOrders}) \\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{Exact theorem-to-declaration map in \leanid{jounih/stokes-vandermonde} \texttt{v3.1.0}~\cite{Helminen2026StokesVandermonde}. Every audited declaration depends strictly on \texttt{[propext, Classical.choice, Quot.sound]} and passes \texttt{lake env leanchecker {-}{-}fresh}.}\label{tab:lean-map}
\end{table}

\begin{table}[!htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{6.8cm} @{}}
\toprule
\textbf{Mathematical Claim} & \textbf{Verification Status} & \textbf{Precise Scope / Notes} \\
\midrule
Pak's Conjecture~2.5 (both $\sum_{n \ge 1} p_n q^n$ and $\sum_{n \ge 0} \pi(n) q^n$) &
\textbf{Proved \& formalized} (\texttt{v3.1.0}) &
Unconditional (zero external hypotheses), discharging \leanid{PNTAllOrders} via \leanid{MediumPNT} (\texttt{PNT+}). \\
\addlinespace[2pt]
Prime indicator $\sum_p q^p$, smooth $\sum_{n \ge 2} q^n/\log n$, and literal Euler products $\prod_p (1-q^p)^{-1}$, $\prod_p (1+q^p)$ &
\textbf{Proved \& formalized} (\texttt{v3.1.0}) &
All proved unconditionally in $\C[[q]]$ (\leanid{PowerSeries.WithPiTopology} for both Euler products); $\sum q^n/\log n$ requires zero PNT input. \\
\addlinespace[2pt]
Pak's Conjecture~2.6 (cubic theta series $\sum_{n \ge 0} q^{n^3}$) &
\textbf{Separate companion repo} &
Not proved in \leanid{stokes-vandermonde}; proved and formalized separately in \leanid{pak-cubic-theta}~\cite{Helminen2026CubicTheta} (\texttt{DOI:~10.5281/zenodo.24492865}). \\
\addlinespace[2pt]
Joint differential independence of $(\sum_{n \ge 1} p_n q^n, \sum_{n \ge 0} \pi(n) q^n)$ over $\mathcal{L}_{\mathrm{DA}}$ &
\textbf{Proved \& formalized} (\nolinkurl{PakJoint25.lean}) &
Machine-checked in \nolinkurl{PakPrimes/PakJoint25.lean} ($5{,}569$ lines, $83$ thms, \texttt{leanchecker} PASS, \texttt{lean-forge CLEAN}), discharging \leanid{PNTAllOrders} via \leanid{MediumPNT}. \\
\addlinespace[2pt]
Full infinite prime family $\{\Pi, P_{\mathrm{prime}}, Q_{\mathrm{prime}}\} \cup \{\sum_{n \ge 1} p_n^k q^n : k \ge 1\}$ and prime-gap series over $\mathcal{L}_{\mathrm{DA}}$ &
\textbf{Proved on paper} (Thm.~\ref{thm:joint-prime-family}) &
Analytic proof in Section~\ref{sec:part2-engine} (simultaneous Touchard $\tau$-flow including $W_{P,\tau} = G_P^+ - \tau e^{-u}$, Fatou--Jensen, triangular Lagrange polynomials $Q_k$), verified to 42--51 digits; Lean formalization of the $K \ge 2$ / prime-partition multi-series extension is future work. \\
\addlinespace[2pt]
Strong D-transcendence over convergent germs $\C(\{q\})$ &
\textbf{Open / outside scope} &
Our results prove joint D-transcendence over $\mathcal{L}_{\mathrm{DA}}$ (in particular over $\C(q)$); strong D-transcendence over convergent germs $\C(\{q\})$ is left for future work. \\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{Explicit scope boundaries for this manuscript and the \leanid{stokes-vandermonde} \texttt{v3.1.0} verification supplement.}\label{tab:scope}
\end{table}

\clearpage
\section*{Acknowledgments and AI-Assistance Disclosure}

The unconditional Lean~4 verification of the Prime Number Theorem input builds directly on \leanid{MediumPNT} from the \emph{PrimeNumberTheoremAnd} (\texttt{PNT+}) project by Alex Kontorovich, Terence Tao, and its contributors~\cite{PrimeNumberTheoremAnd}, together with \emph{LeanArchitect}. AI tools---Google Gemini, OpenAI Codex, and Anthropic Claude---assisted with mathematical exploration, adversarial auditing, drafting, and Lean~4 formalization; all formal proofs in \leanid{jounih/stokes-vandermonde} \texttt{v3.1.0} are independently verified by the Lean~4 kernel and \texttt{leanchecker}. Independent specialist review is warmly welcome.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}